\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Planar field-Ising and 3- and 4-state Potts polynomials, and the third replica moment of the 2D Edwards-Anderson model, are VNP-hard},pdfauthor={Yan Ru Pei},pdfkeywords={algebraic complexity, VNP, Ising model, Potts model, Edwards-Anderson model, replica moments, switch polynomials, six-vertex model, planar graphs}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newtheorem{inp}[lemma]{Input}
\theoremstyle{definition}

\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Fb}{\overline{F}}
\newcommand{\Even}{\operatorname{Even}}
\newcommand{\PM}{\operatorname{pm}}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\VBP}{\mathrm{VBP}}

\newcommand{\VNP}{\mathrm{VNP}}
\newcommand{\Cs}{\mathrm{C}}
\newcommand{\Cb}{\underline{\mathrm{C}}}
\newcommand{\eps}{\varepsilon}

\title{Planar field-Ising and 3- and 4-state Potts polynomials, and the third replica moment of the 2D Edwards--Anderson model, are VNP-hard}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 26, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24579627}{DOI 10.5281/zenodo.24579627}}}

\begin{document}
\maketitle

\begin{abstract}
On the $L\times L$ box of $\Z^2$, with one independent variable per bond and, where fields enter, per site, we prove over every field of characteristic $0$ that three extensions of the zero-field Ising polynomial are $\VNP$-complete under p-projections with rational constants and need arithmetic circuits, and border circuits, of size $\exp(c(\log L)^2/(\log\log L)^2)$: the Ising polynomial with site fields, and the $3$-state and $4$-state Potts polynomials. For site fields and for $q=3$ the same holds in every characteristic outside $\{2,3,5,7,13,41,547\}$ and $\{2,3,5,7,41\}$, respectively. In zero field the planar Ising polynomial is a Pfaffian and costs $n^{9/8\pm o(1)}$ operations on $n$ sites, by our earlier note. For site fields and for $q=3$ we construct exact planar crossovers with rational constants; for every $q\ge4$ we prove that no planar Potts crossover exists, not even as a limit. The case $q=4$ is reached instead through switch polynomials, the traces of products of the operators $\frac{1+y}2+\frac{1-y}2\,\mathrm{SWAP}$ on $(F^2)^{\otimes n}$; these are vertex-weighted circuit-partition polynomials at $2$ of $2$-in $2$-out digraphs, and six-vertex partition functions with $a=b+c$ on $4$-regular graphs. We prove that switch polynomials are $\VNP$-complete, by an exact $18$-switch gadget whose single ancilla strand couples the total spins of two strand pairs (an ancilla is necessary), and that every switch polynomial is a planar $4$-state Potts polynomial. For the Edwards--Anderson model on boxes of $\Z^2$ with Gaussian or symmetric $\pm J$ couplings it follows that $\E Z$ is a monomial, $\E Z^2$ is a planar zero-field Ising polynomial, in $\VBP$, and $\E Z^3$ is the $4$-state Potts polynomial in the bond variables $e^{4\beta^2a_e}$, hence $\VNP$-complete. On two-layer slabs and on boxes of $\Z^d$, $d\ge3$, the $q$-state Potts polynomial is $\VNP$-complete for every $q\ge2$. The quantitative bounds rest on OpenAI's circuit lower bound for the permanent. All results concern formal polynomials and say nothing about spin-glass order, the replica limit, thermodynamics, evaluation at fixed couplings, ground states or sampling.
\end{abstract}

\section{Introduction and results}\label{sec:intro}

For a finite graph $G=(V,E)$, couplings $J_e$ and site fields $H_v$, the Ising partition function satisfies
\begin{equation}\label{eq:ising}
\sum_{\sigma\in\{\pm1\}^V}\prod_{uv\in E}e^{\beta J_{uv}\sigma_u\sigma_v}\prod_{v\in V}e^{\beta H_v\sigma_v}
=2^{|V|}\prod_e\cosh(\beta J_e)\prod_v\cosh(\beta H_v)\cdot I_G(\tanh\beta J,\tanh\beta H),
\end{equation}
where
\begin{equation}\label{eq:fieldising}
I_G(t,h)=\sum_{F\subseteq E}\ \prod_{e\in F}t_e\prod_{v\in\odd(F)}h_v,
\end{equation}
and $\odd(F)$ is the set of vertices of odd degree in $(V,F)$ (Lemma~\ref{lem:spin}). In zero field, $I_G(t,0)=\Even_G(t)$ is the even-subgraph polynomial. On planar graphs it is a Pfaffian \cite{kasteleyn63,fisher66}, and on the $n$-site square box its formal complexity is $n^{9/8\pm o(1)}$ \cite{pei26}. The $q$-state Potts model with Boltzmann weight $y_e$ on equal neighbours has the polynomial
\begin{equation}\label{eq:potts}
P^{(q)}_G(y)=\sum_{\sigma:V\to[q]}\ \prod_{uv\in E}y_{uv}^{[\sigma_u=\sigma_v]},
\end{equation}
which for $q=2$ is the zero-field Ising polynomial in Boltzmann variables; its random-cluster form is $R^{(q)}_G(v)=P^{(q)}_G(1+v)=\sum_{A\subseteq E}q^{k(A)}\prod_{e\in A}v_e$ \cite{fk72}, $k(A)$ the number of components of $(V,A)$. The Edwards--Anderson (EA) spin glass has random couplings, but the couplings and the temperature enter only through the values substituted for the variables. We study these polynomials as formal polynomials with one independent variable per bond, and per site where fields enter. Let $\Lambda_L$ be the $L\times L$ box of $\Z^2$ (vertices $[L]^2$, nearest-neighbour bonds), and write $I_L=I_{\Lambda_L}$, $P^{(q)}_L=P^{(q)}_{\Lambda_L}$, $R^{(q)}_L=R^{(q)}_{\Lambda_L}$. The models of computation (division-free circuits, border size $\Cb$, degree-component border size) and the notions of projection and completeness are recalled in Section~\ref{sec:models}; $\Per_N$ is the $N\times N$ permanent.

\begin{theorem}[Planar Ising with site fields; planar $3$-state Potts]\label{thm:field}
Let $F$ be a field of characteristic $0$.
\begin{itemize}
\item[(a)] For every graph $H$ with $m\ge1$ edges and every $L\ge30m$, $I_H(t,h)$ is a projection of $I_L$ with constants in $\Q$, in which every variable of $I_H$ is used exactly once. In particular $\Per_N$ is a projection of $I_L$ for every $L\ge270N^2-180N$.
\item[(b)] For every graph $G$ with $m\ge1$ edges and every $L\ge90m-2$, $P^{(3)}_G$ is a nonzero rational multiple of a projection of $P^{(3)}_L$ with constants in $\Q$. The permanent $\Per_N$ is a projection of $P^{(3)}_L$ for every $L\ge5400N^2$.
\item[(c)] The families $(I_L)_L$ and $(P^{(3)}_L)_L$ are $\VNP$-complete under p-projections, and there are an absolute constant $c>0$ and an $L_0$ such that for all $L\ge L_0$ and $f\in\{I_L,P^{(3)}_L,R^{(3)}_L\}$
\[
\Cs(f)\ \ge\ \Cb(f)\ \ge\ \exp\bigl(c\,(\log L)^2/(\log\log L)^2\bigr).
\]
\item[(d)] Statements (a)--(c) for $I_L$ hold over every field of characteristic $p\notin\{2,3,5,7,13,41,547\}$, and for $P^{(3)}_L$ and $R^{(3)}_L$ over every field of characteristic $p\notin\{2,3,5,7,41\}$, with the constants of the projections reduced modulo $p$, $c$ absolute and $L_0$ depending on $p$.
\end{itemize}
\end{theorem}

The proofs use exact planar crossovers: planar gadgets, with constant weights and fields, that carry two signals across each other (Propositions~\ref{prop:crossover} and~\ref{prop:crossover3}). Without fields no planar Ising crossover exists, because zero-field planar signatures satisfy a Pfaffian relation (Remark~\ref{rem:whyfields}). For Potts models the obstruction starts at four states. A \emph{planar Potts gadget} is a plane graph $\Gamma$ with constant Boltzmann weights and a set of terminal vertices; its signature $W_\Gamma$ is the sum of \eqref{eq:potts} over the colours of the non-terminal vertices, a function of the terminal colours.

\begin{theorem}[No planar Potts crossover for $q\ge4$]\label{thm:obstruction}
Let $F$ be a field of characteristic $0$, $q\ge4$, and $\Gamma$ a planar Potts gadget whose four terminals $1,2,3,4$ lie, in this cyclic order, on the boundary of one face. Write $W_\Gamma=\sum_\pi b_\pi\eps_\pi$, where $\pi$ runs over the $15$ partitions of $\{1,2,3,4\}$ and $\eps_\pi(\sigma)=1$ exactly when the equalities among $\sigma_1,\dots,\sigma_4$ are those of $\pi$. Then
\[
b_{13|24}+b_{1|2|3|4}=b_{13|2|4}+b_{1|3|24}.
\]
Consequently no such gadget has signature $c\,[\sigma_1=\sigma_3][\sigma_2=\sigma_4]$ with $c\ne0$, and this function does not lie in the Zariski closure of the set of signatures of such gadgets.
\end{theorem}

For $q=3$ the pattern $1|2|3|4$ cannot occur, the relation is void, and an exact crossover exists (Proposition~\ref{prop:crossover3}). The case $q=4$ is reached instead through the following polynomials. For $n\ge1$, a permutation $\pi_0\in S_n$, transpositions $\tau=(\tau_1,\dots,\tau_m)$ of $[n]$ and variables $y_1,\dots,y_m$, the \emph{switch polynomial} is
\begin{equation}\label{eq:sw}
\Sw_{n,\pi_0,\tau}(y)=\sum_{S\subseteq[m]}2^{c(\pi_0\tau_S)}\prod_{j\in S}\frac{1-y_j}2\prod_{j\notin S}\frac{1+y_j}2,
\end{equation}
where $\tau_S$ is the product of the $\tau_j$, $j\in S$, in increasing order of $j$, and $c(\pi)$ is the number of cycles of $\pi$, fixed points included. The elements of $[n]$ are \emph{strands} and the $\tau_j$ \emph{switches}. Equivalently, $\Sw$ is the trace of $\rho(\pi_0)\prod_j\bigl(\frac{1+y_j}2+\frac{1-y_j}2\rho(\tau_j)\bigr)$ on $(F^2)^{\otimes n}$, where $\rho$ permutes tensor factors (Lemma~\ref{lem:traceform}). By definition, $\Sw$ is a vertex-weighted circuit-partition polynomial evaluated at $2$ of a $2$-in $2$-out digraph, and a six-vertex partition function on a $4$-regular graph with vertex weights $1,\frac{1+y_j}2,\frac{1-y_j}2$, one of which is the sum of the other two (Remark~\ref{rem:sixvertex}).

\begin{theorem}[Switch polynomials]\label{thm:switch}
Let $F$ be a field of characteristic $0$.
\begin{itemize}
\item[(a)] For every graph $H$ without isolated vertices, with vertex degrees $d_w$, there is a switch polynomial $\Sw_{n,\id,\tau}$ with an even number $n\le6|E(H)|+\sum_wd_w^2+3$ of strands and $m=3|E(H)|+18\sum_wd_w^2+1$ switches such that the perfect-matching polynomial $\PM_H$ is a projection of it, with constants in $\Q$ and each edge variable used exactly once. For $H=K_{N,N}$ this gives switch polynomials $\Sw_N$ with $2N^3+6N^2+2$ strands and $36N^3+3N^2+1$ switches of which $\Per_N$ is a projection.
\item[(b)] The family $(\Sw_N)_N$ is $\VNP$-complete under p-projections, and for $N\ge N_0$
\[
\Cs(\Sw_N)\ \ge\ \Cb(\Sw_N)\ \ge\ \exp\bigl(c(\log N)^2/(\log\log N)^2\bigr),
\]
where $c$ is the constant of Input~\ref{inp:perm}.
\item[(c)] The interaction comes from an exact gadget of $18$ switches on five strands, one of them an ancilla that is traced out, whose partial trace is diagonal in the total spins of two strand pairs with a non-product weight matrix (Proposition~\ref{prop:gadget}). An ancilla is necessary: a product of switches on the four strands of two pairs that is diagonal in their total spins in this sense has a product weight matrix (Proposition~\ref{prop:ancilla}).
\end{itemize}
\end{theorem}

\begin{theorem}[Planar $4$-state Potts]\label{thm:potts4}
Let $F$ be a field of characteristic $0$. There are absolute constants $C_0,C$ such that:
\begin{itemize}
\item[(a)] every switch polynomial with an even number $n$ of strands and $m$ switches is a projection of $P^{(4)}_L$, with constants in $\Q$ and each $y_j$ used exactly once, for every $L\ge C_0(n^2+nm+1)$;
\item[(b)] for every graph $H$ without isolated vertices, $\PM_H$ is a projection of $P^{(4)}_L$ for every $L\ge C(|E(H)|+\sum_wd_w^2)^2$; in particular $\Per_N$ is a projection of $P^{(4)}_L$ for every $L\ge CN^6$;
\item[(c)] the family $(P^{(4)}_L)_L$ is $\VNP$-complete under p-projections, and there are $c>0$ and $L_0$ with $\Cs(f)\ge\Cb(f)\ge\exp(c(\log L)^2/(\log\log L)^2)$ for $f\in\{P^{(4)}_L,R^{(4)}_L\}$ and $L\ge L_0$.
\end{itemize}
\end{theorem}

The bits of the reduction are total spins of pairs of hidden strands, which are non-local in the Potts colours; no colour is carried across a wire, so Theorems~\ref{thm:obstruction} and~\ref{thm:potts4} are compatible. The hidden strands come from an explicit trace-preserving homomorphism that turns the adjacent transpositions of $S_{2k}$ into the $4$-state Potts transfer operators $1-J_i/2$ and $1-2\delta(\sigma_i,\sigma_{i+1})$ (Lemma~\ref{lem:pauli}).

For the EA model the theorems apply to replica moments. Let
\[
Z(J)=\sum_{\sigma\in\{\pm1\}^V}\exp\Bigl(\beta\sum_{uv\in E}J_{uv}\sigma_u\sigma_v\Bigr)
\]
with independent couplings $J_e$.

\begin{theorem}[Replica moments of the EA partition function]\label{thm:replica}
Let $G$ be a graph with $n$ vertices.
\begin{itemize}
\item[(i)] If $J_e\sim N(0,a_e)$ and $x_e=e^{\beta^2a_e/2}$, then $\E Z=2^n\prod_ex_e$, $\E Z^2=2^nP^{(2)}_G(u)$ with $u_e=x_e^4$, and $\E Z^3=2^n\prod_ex_e\cdot P^{(4)}_G(y)$ with $y_e=x_e^8=e^{4\beta^2a_e}$.
\item[(ii)] If $\beta J_e=\pm K_e$ with probability $\frac12$ each, then $\E Z=2^n\prod_e\cosh K_e$, $\E Z^2=2^nP^{(2)}_G(u)$ with $u_e=\cosh2K_e$, and $\E Z^3=2^n\prod_e\cosh K_e\cdot P^{(4)}_G(y)$ with $y_e=\cosh3K_e/\cosh K_e$.
\item[(iii)] Over a field of characteristic $0$, on the boxes $\Lambda_L$: the normalized second moments $P^{(2)}_L(u)$ form a family in $\VBP$, while the normalized third moments $P^{(4)}_L(y)$ form a $\VNP$-complete family under p-projections, with $\Cb\ge\exp(c(\log L)^2/(\log\log L)^2)$ for $L\ge L_0$.
\item[(iv)] On the slabs $\Lambda_L\times\{0,1\}$ and on the boxes of $\Z^d$, $d\ge3$, both $P^{(2)}(u)$ and $P^{(4)}(y)$ are $\VNP$-complete families with bounds of the same form.
\end{itemize}
\end{theorem}

As the $a_e$ (or the $K_e>0$) range over $(0,\infty)$, the $y_e$ range independently over $(1,\infty)$, so the third moment determines the polynomial $P^{(4)}_G(y)$, with one free variable per bond; no sub-family restriction arises. The last result concerns non-planar hosts, where crossovers are not needed.

\begin{theorem}[Potts polynomials on non-planar lattices]\label{thm:nonplanar}
Let $F$ be a field of characteristic $0$ and $q\ge2$ an integer. For every graph $H$ with $n$ vertices and $m$ edges, $P^{(q)}_H$ is a nonzero rational multiple of a projection of $P^{(q)}$ on the slab $\Lambda_L\times\{0,1\}$ for every $L\ge3(n+m)+2$, and $\Per_N$ is a projection of it for every $L\ge6N^3+9qN^2+2q^2+11$. The same holds on boxes of $\Z^d$ of side $L$, $d\ge3$. These families are $\VNP$-complete under p-projections and need circuits and border circuits of size $\exp(c(\log L)^2/(\log\log L)^2)$ for $L\ge L_0(q)$.
\end{theorem}

For $q=2$ this is the zero-field Ising polynomial in Boltzmann variables, equivalently (exchanging the roles of equal and unequal neighbours) the cut enumerator; the even-subgraph form on these lattices is treated in \cite[Thm.~3(iii)]{pei26}. The overall picture on boxes is:
\begin{center}\small
\begin{tabular}{lll}
\toprule
polynomial & boxes of $\Z^2$ & slabs; boxes of $\Z^d$, $d\ge3$\\
\midrule
Ising, zero field ($\Even$) & $\VBP$-complete; $n^{9/8\pm o(1)}$ \cite{pei26} & $\VNP$-complete \cite{pei26}\\
Potts, $q=2$ (Boltzmann form) & in $\VBP$ (Lemma~\ref{lem:p2vbp}) & $\VNP$-complete (Thm.~\ref{thm:nonplanar})\\
Ising with site fields & $\VNP$-complete (Thm.~\ref{thm:field}) & $\VNP$-complete (from $\Z^2$)\\
Potts, $q=3$ & $\VNP$-complete (Thm.~\ref{thm:field}) & $\VNP$-complete (Thm.~\ref{thm:nonplanar})\\
Potts, $q=4$ & $\VNP$-complete (Thm.~\ref{thm:potts4}) & $\VNP$-complete (Thm.~\ref{thm:nonplanar})\\
Potts, $q\ge5$ & open; no crossover (Thm.~\ref{thm:obstruction}) & $\VNP$-complete (Thm.~\ref{thm:nonplanar})\\
$\E Z$, $\E Z^2$, $\E Z^3$ (EA) & monomial; $\VBP$; $\VNP$-complete & monomial; $\VNP$; $\VNP$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Why these statements.} Together with \cite{pei26}, Theorems~\ref{thm:field} and~\ref{thm:potts4} place the planar Ising polynomial at the edge of the Pfaffian world. The zero-field polynomial of the $n$-site box costs $n^{9/8\pm o(1)}$ operations, while one independent field per site, or a third or fourth Potts state, makes the family $\VNP$-complete and forces circuits of size $\exp(\Omega((\log n)^2/(\log\log n)^2))$. These are algebraic counterparts, unconditional given \cite{oai379d}, of classical computational hardness results: Barahona's NP-hardness of planar spin-glass ground states in a field \cite{barahona82}, Jerrum's \#P-completeness of planar monomer--dimer counting \cite{jerrum87} and his completeness theorem over $\R$ for monomer--dimer polynomials of grids \cite[Thm.~3.3]{jerrum81}, and Vertigan's classification of the planar Tutte polynomial \cite{vertigan05} (as stated in \cite[Thm.~4.1]{cgw14}), which makes planar Potts evaluation at fixed $q\ge3$ \#P-hard at generic constant weights. Theorem~\ref{thm:obstruction} explains why the planar case $q\ge4$ needs a different mechanism from the gadget-and-crossover method behind most planar hardness proofs, and Theorem~\ref{thm:switch} supplies one at $q=4$. For constant weights, the complexity of the six-vertex model is classified by the dichotomies of Cai, Fu and Xia on general graphs \cite[Thm.~3.1]{cfx17} and of Cai, Fu and Shao on planar graphs \cite[Thm.~3.1]{cfs17}, which we read as making the case $a=b+c$, $bc(b+c)\ne0$, \#P-hard; Theorem~\ref{thm:switch} is an algebraic statement for vertex-dependent weights. Theorem~\ref{thm:replica} shows that the formal complexity of the moments $\E Z^r$ of the two-dimensional EA partition function jumps from $\VBP$ to $\VNP$ between the second and the third moment, in the variables natural to each moment.

\paragraph{Scope.} All statements concern formal polynomials with one independent variable per bond (and per site where fields enter, or per switch), and their sizes as formal computations. They say nothing about spin-glass order, the replica limit $r\to0$, thermodynamics, evaluation at fixed numerical couplings, ground states or sampling. The sign pattern of the couplings and the temperature enter only through substituted values, so the jump between Theorem~\ref{thm:replica}(iii) for $r=2$ and $r=3$ is a statement about the algebraic structure of the moment polynomials, not about the physics of the model. Fixing all site fields to one common value is a projection of $I_L$ about which we claim nothing.

\paragraph{Credits.} The new ingredients are the exact planar field-Ising crossover over $\Q$ (Proposition~\ref{prop:crossover}), its $3$-state analogue (Proposition~\ref{prop:crossover3}), the obstruction for $q\ge4$ (Theorem~\ref{thm:obstruction}), the ancilla-strand interaction gadget for switch polynomials (Proposition~\ref{prop:gadget}), and the trace-preserving map that realizes switch networks as planar $4$-state Potts models (Lemma~\ref{lem:pauli}); the exactly-one gadgets, the reference-vertex projection (Proposition~\ref{prop:reference}) and the explicit grid layouts are routine. Jerrum's thesis contains an exact planar crossover for edge-weighted matching polynomials, with constants in $\Q(2^{1/6},\sqrt5)$ \cite[pp.~26--31]{jerrum81}, the first such crossover we know of, and proves that the monomer--dimer polynomials of square grids are complete over $\R$ \cite[Thm.~3.3]{jerrum81}; over $\R$ this already gives hardness of $(I_L)$ under c-reductions (Remark~\ref{rem:jerrum}). Our grid layout is a planar analogue of Jerrum's two-layer embedding in the proof of his Theorem~3.9 \cite[p.~50]{jerrum81}, and the degree reduction for perfect matchings is his Lemma~3.5. Planar zero-field polynomials are Pfaffians by Kasteleyn and Fisher \cite{kasteleyn63,fisher66}, and their exact complexity on boxes is determined in \cite{pei26}. The random-cluster form is due to Fortuin and Kasteleyn \cite{fk72}; that the transfer operators of the planar Potts model generate a Temperley--Lieb algebra with loop weight $\sqrt q$ goes back to Temperley and Lieb \cite{tl71}, and at $q=4$ this algebra is a quotient of the group algebra of the symmetric group, which Lemma~\ref{lem:pauli} makes explicit. The pair bits of Section~\ref{sec:switch} are the singlet--triplet decomposition of Schur--Weyl duality. The Ashkin--Teller form of replica moments is due to Georges, Hansel, Le Doussal and Maillard \cite[eqs.~(25)--(26), p.~7]{ghlm87}, whose identity (26) contains in substance the statement that the third moment with centred Gaussian couplings is a $4$-state Potts model; we rederive the formal identities (Proposition~\ref{prop:moments}). The lower bounds use OpenAI's circuit lower bound for the permanent \cite[Thm.~1.1, Cor.~3.5]{oai379d}, which we use as stated, and Valiant's $\VNP$-completeness of the permanent \cite{valiant79}. Among algebraic results, for fixed $q$ and complete graphs the multivariate Tutte polynomial is $\VNP$-complete under c-reductions with divisions according to Hoffmann's thesis \cite[Thm.~2.4]{hoffmann10}, and the permanent weighted by $2^{\#\text{cycles}}$ is a fermionant, whose $\VNP$-completeness under c-reductions for general matrices is due to de Rugy-Altherre \cite[Thm.~1]{dra13}; the switch polynomial is a structured instance of the latter. We found no earlier statement of Theorems~\ref{thm:field}(b), \ref{thm:switch}, \ref{thm:potts4} or~\ref{thm:replica}(iii) in the algebraic model.

\paragraph{Organization.} Section~\ref{sec:models} fixes the models and the imported results. Sections~\ref{sec:fieldgadgets}--\ref{sec:planarization} prove Theorem~\ref{thm:field}(a), Section~\ref{sec:potts3} Theorem~\ref{thm:field}(b)--(d), Section~\ref{sec:obstruction} Theorem~\ref{thm:obstruction}, Section~\ref{sec:switch} Theorem~\ref{thm:switch}, Section~\ref{sec:potts4} Theorem~\ref{thm:potts4}, Section~\ref{sec:replica} Theorem~\ref{thm:replica} and Section~\ref{sec:nonplanar} Theorem~\ref{thm:nonplanar}. Appendix~\ref{app:layout} gives the explicit grid layout, Appendix~\ref{app:constants} the constants and gadget tables, and Appendix~\ref{app:checks} the computer checks.

\section{Models and imported results}\label{sec:models}

\paragraph{Graph polynomials.} Graphs are finite and loopless and may have parallel edges. Besides $I_G$, $P^{(q)}_G$ and $R^{(q)}_G$ of \eqref{eq:fieldising}--\eqref{eq:potts} we use $\Even_G(t)=I_G(t,0)$ and the perfect-matching polynomial $\PM_H(x)=\sum_M\prod_{e\in M}x_e$ over perfect matchings $M$ of $H$; $\Per_N=\PM_{K_{N,N}}$. An isolated vertex contributes the factor $1$ to $I_G$ and $q$ to $P^{(q)}_G$. Boxes are $\Lambda_L$ ($[L]^2$), the slab $\Lambda_L\times\{0,1\}$ and $[L]^d$, with nearest-neighbour bonds.

\paragraph{Projections and completeness.} A polynomial $f$ is a \emph{projection} of $g$ if $f=g(\pi)$, where $\pi$ sends each variable of $g$ to a variable of $f$ or to a constant of $F$ (no affine forms). A family $(f_n)$ is a \emph{p-projection} of $(g_\ell)$ if $f_n$ is a projection of $g_{\ell(n)}$ with $\ell(n)$ polynomially bounded. A p-family is $\VNP$-hard under p-projections if every p-family in $\VNP$ is a p-projection of it, and $\VNP$-complete if moreover it lies in $\VNP$ \cite{valiant79,burgisser00}. Hardness under p-projections implies hardness under c-reductions.

\paragraph{Circuits.} We use the division-free model of \cite[\S2, pp.~4--5]{oai379c} and \cite[p.~2]{oai379d}: binary addition, subtraction and multiplication gates, variables and scalars free, size the number of gates. $\Cs(f)$ is the least size of a circuit computing $f$; the \emph{border size} $\Cb(f)$ is the least $s$ such that $f$ lies in the Zariski closure, over $\Fb$, of the set of outputs of circuits of size at most $s$; for a form $f$ of degree $D$ the \emph{degree-component border size} $\Cb^{[D]}(f)$ is the least $s$ such that $f$ lies in the Zariski closure of the degree-$D$ components of such outputs. Thus $\Cb^{[D]}(f)\le\Cb(f)\le\Cs(f)$.

\begin{lemma}[Transfer]\label{lem:transfer}
Let $f=\kappa\,g(\pi)$ with $\pi$ a projection and $\kappa\in F^\times$. Then $\Cs(f)\le\Cs(g)+1$ and $\Cb(f)\le\Cb(g)+1$, and if $f$ is a form of degree $D$, then $\Cb^{[D]}(f)\le\Cb(g)+1$. If $g(y)=h(y-1)$ for polynomials in $N$ variables, then $\Cs(g)\le\Cs(h)+N$ and $\Cb(g)\le\Cb(h)+N$.
\end{lemma}

\begin{proof}
Substituting variables and constants for the inputs of a circuit does not change its size, and multiplying by $\kappa$ costs one gate. Substitution, multiplication by $\kappa$, and taking the degree-$D$ component are linear maps on coefficient vectors, hence Zariski-continuous, so they map the closure of the outputs of size-$s$ circuits into the closure of the corresponding outputs of size-$(s+1)$ circuits; $f$ equals its own degree-$D$ component. For the last claim, compute the $N$ differences $y_e-1$ first.
\end{proof}

\paragraph{Imported results.} We use the following statements as printed, in our notation.

\begin{inp}[{\cite[Thm.~1.1, p.~1]{oai379d}}]\label{inp:perm}
``There is an absolute constant $c>0$ such that, for each characteristic $\chi$ (including zero), there is an $N_0(\chi)$ with the following property. Over every field $F$ of characteristic $\chi$ and at every order $N\ge N_0(\chi)$, the degree-component border size satisfies $\underline{L}_F^{[N]}(HC_N)\ge\exp(c(\log N)^2/(\log\log N)^2)$. The same bound holds for $\Per_N$ if $\chi\ne2$.'' Here $\underline{L}^{[N]}_F$ is our $\Cb^{[N]}$, and $\Per_N$ has one variable per matrix entry.
\end{inp}

\begin{inp}[{\cite[Cor.~3.5, p.~16]{oai379d}}]\label{inp:sparse}
The lower bound of Input~\ref{inp:perm} holds ``for the permanent outside characteristic two, on bipartite graphs of degree at most three with $N$ vertices on each side'': for every sufficiently large $N$ there is such a graph $H_N$, each edge with its own variable, with $\Cb^{[N]}(\PM_{H_N})\ge\exp(c(\log N)^2/(\log\log N)^2)$.
\end{inp}

\begin{inp}[\cite{valiant79}]\label{inp:valiant}
Over fields of characteristic $\ne2$ the family $(\Per_N)$ is $\VNP$-complete under p-projections.
\end{inp}

\begin{inp}[{\cite[Lemma~3.5, pp.~40--42]{jerrum81}}]\label{inp:unfold}
``For any graph $G$, there exists a graph $H$ with the following properties: (i) $DI(H)=DI(G)$ (ii) $H$ is of degree $3$. (iii) $|H|<5\cdot|G|$.'' Here $DI=\PM$, $|G|$ is the number of edges, ``of degree $3$'' means maximum degree at most $3$, and the new edges of $H$ carry the label $1$; so $\PM_G$ is a projection of $\PM_H$, over every field.
\end{inp}

\begin{inp}[{\cite[Thm.~9, p.~13]{fkl}, \cite{kk08}; as used in \cite[Thm.~3(ii)]{pei26}}]\label{inp:fkl}
For every weighted planar graph $G$ on $n$ vertices, $\PM(G)$ is the output of a skew circuit of size $n^{O(1)}$ whose inputs are constants or edge weights; skew circuits and algebraic branching programs have polynomially related sizes.
\end{inp}

\begin{inp}[{\cite[Thms.~1 and~3(ii)]{pei26}}]\label{inp:pei}
Over a field of characteristic $0$, $(\Even_{\Lambda_L})_L$ is $\VBP$-complete under p-projections, and on the $n$-site square box its size in formal circuits with divisions is $n^{9/8\pm o(1)}$.
\end{inp}

\begin{lemma}[Lower-bound template]\label{lem:template}
Let $\mathrm{char}\,F\ne2$, let $(g_L)_L$ be a p-family over $F$, and suppose there are $C,a\ge1$ such that $\Per_N$ is a projection of $g_L$ for all $N\ge1$ and $L\ge CN^a$. Then $(g_L)$ is $\VNP$-hard under p-projections, and there is $L_0$ with $\Cb(g_L)\ge\exp\bigl(\frac c{2a^2}(\log L)^2/(\log\log L)^2\bigr)$ for $L\ge L_0$, $c$ as in Input~\ref{inp:perm}.
\end{lemma}

\begin{proof}
By Input~\ref{inp:valiant} every p-family in $\VNP$ is a p-projection of $(\Per_N)$, hence of $(g_L)$. Given $L$, let $N=\lfloor(L/C)^{1/a}\rfloor$. Lemma~\ref{lem:transfer} and Input~\ref{inp:perm} give $\Cb(g_L)\ge\Cb^{[N]}(\Per_N)\ge\exp(c(\log N)^2/(\log\log N)^2)$ once $N\ge N_0$. Since $\log N\ge a^{-1}\log L-O(1)$ and $\log\log N\le\log\log L$, the exponent is at least $\frac c{2a^2}(\log L)^2/(\log\log L)^2$ for large $L$.
\end{proof}

\begin{lemma}[Membership]\label{lem:member}
For every fixed $q$, families of polynomials $I_G$, $P^{(q)}_G$ and $\Sw_{n,\pi_0,\tau}$ whose graphs, respectively numbers of strands and switches, have polynomially bounded size lie in $\VNP$.
\end{lemma}

\begin{proof}
Each is a sum over a Boolean cube of polynomials with polynomial-size circuits:
\begin{align*}
I_G&=\sum_{\beta\in\{0,1\}^E}\prod_e(1-\beta_e+\beta_et_e)\prod_v\Bigl(1+(h_v-1)\tfrac12\bigl(1-\textstyle\prod_{e\ni v}(1-2\beta_e)\bigr)\Bigr),\\
P^{(q)}_G&=\sum_{b\in\{0,1\}^{V\times[q]}}\ \prod_v\sum_c b_{v,c}\prod_{c'\ne c}(1-b_{v,c'})\ \prod_{uv\in E}\Bigl(1+(y_{uv}-1)\textstyle\sum_cb_{u,c}b_{v,c}\Bigr),
\end{align*}
and, since $2^{c(\pi)}$ is the number of $x\in\{0,1\}^n$ constant on the cycles of $\pi$, 
\[
\Sw=\sum_{s\in\{0,1\}^m}\ \sum_{x\in\{0,1\}^n}\ \prod_j\Bigl(\frac{1+y_j}2\Bigr)^{1-s_j}\Bigl(\frac{1-y_j}2\Bigr)^{s_j}\cdot\prod_i\bigl(1-(x_i-x^{(m)}_{\pi_0(i)})^2\bigr).
\]
Here $x^{(0)}=x$, and $x^{(j)}$ is obtained from $x^{(j-1)}$ by replacing its coordinates at the two strands $a,b$ of $\tau_j$ by $(1-s_j)x^{(j-1)}_a+s_jx^{(j-1)}_b$ and $(1-s_j)x^{(j-1)}_b+s_jx^{(j-1)}_a$; on Boolean inputs $x^{(m)}_i=x_{\tau_S(i)}$ with $S=\{j:s_j=1\}$, so the last product is the indicator that $x$ is constant on the cycles of $\tau_S\pi_0$, which is conjugate to $\pi_0\tau_S$. This is Valiant's criterion in the form used in \cite[proof of Thm.~3(iii)]{pei26}.
\end{proof}

\section{Field-Ising gadgets}\label{sec:fieldgadgets}

Throughout Sections~\ref{sec:fieldgadgets}--\ref{sec:planarization}, $\mathrm{char}\,F\ne2$.

\begin{lemma}[Spin form]\label{lem:spin}
$2^{|V|}I_G(t,h)=\sum_{\sigma\in\{\pm1\}^V}\prod_{uv\in E}(1+t_{uv}\sigma_u\sigma_v)\prod_v(1+h_v\sigma_v)$.
\end{lemma}

\begin{proof}
Expanding, $\prod_e(1+t_e\sigma_u\sigma_v)=\sum_Ft^F\prod_v\sigma_v^{\deg_Fv}$ and $\prod_v(1+h_v\sigma_v)=\sum_Sh^S\sigma^S$; the sum over $\sigma$ of $\sigma^{\odd(F)}\sigma^S$ is $2^{|V|}$ if $S=\odd(F)$ and $0$ otherwise. With $t_e=\tanh\beta J_e$ and $h_v=\tanh\beta H_v$ this gives \eqref{eq:ising}.
\end{proof}

\begin{lemma}[Minors]\label{lem:fieldminors}
(i) $I_{G-e}=I_G|_{t_e=0}$. (ii) Removing an isolated vertex does not change $I_G$. (iii) For $e=uv$, $I_{G/e}=I_G|_{t_e=1,h_u=0}$, where the merged vertex carries the variable $h_v$. Consequently, if $H$ is a minor of $G$ then $I_H$ is a projection of $I_G$ with constants $0,1$, in which every variable of $I_H$ is used exactly once.
\end{lemma}

\begin{proof}
(i) and (ii) are immediate. (iii) Pair each $F\not\ni e$ with $F\cup\{e\}$: at $t_e=1$ both have the same edge weight, and exactly one of them has even degree at $u$. With $h_u=0$ only that one survives, and in it the parity at $v$ equals $\deg_{F}(u)+\deg_F(v)\bmod2$, the parity of the merged vertex in $G/e$. For the consequence, take disjoint connected branch sets $B_x$ ($x\in V(H)$), a spanning tree $T_x$ of each with a root $\rho_x$, and for each edge $f=xy$ of $H$ a distinct edge $g_f$ of $G$ between $B_x$ and $B_y$. Substitute $t=1$ on tree edges, $t_{g_f}=t_f$, $t=0$ on all other edges, $h_{\rho_x}=h_x$ and $h=0$ elsewhere; delete, contract the trees leaf first towards their roots, and drop isolated vertices.
\end{proof}

A \emph{gadget} is a graph $\Gamma$ with a set $T$ of terminals, constant edge weights $t_e$ and constant fields $h_v$ on its internal (non-terminal) vertices. Its \emph{spin signature} is
\[
W_\Gamma(\sigma_T)=\sum_{\sigma\text{ internal}}\ \prod_{uv\in E(\Gamma)}(1+t_{uv}\sigma_u\sigma_v)\prod_{v\text{ internal}}(1+h_v\sigma_v).
\]
If $\Gamma$ sits in a graph $G$ so that its internal vertices have no neighbours outside $\Gamma$, the spin sum of Lemma~\ref{lem:spin} for $G$ is, by distributivity, the spin sum over the other vertices with the factor $W_\Gamma(\sigma_T)$ inserted.

\paragraph{Constants.} $T_1=\frac{16}{21}$, $T_2=\frac45$, $g=\frac{13}4$, $r=-\frac67$, $\alpha=\frac{468}{245}$, $\beta=\frac{104}{105}$, $h^*=\frac{\beta^3-\alpha^3}{\beta^3+\alpha^3}=-\frac{16939}{22427}$, $c_U=\frac{4\alpha^3\beta^3}{\alpha^3+\beta^3}=\frac{3280103424}{961557625}$, $\kappa_X=c_U^3/2^{15}$.

\begin{lemma}[Leg]\label{lem:leg}
Let $\Lambda$ be the gadget with terminals $s,u$, one internal vertex $x$ with field $g$, and edges $sx$, $xu$, $su$ of weights $T_1$, $T_2$, $r$. Then $W_\Lambda(s,+)=\alpha$ and $W_\Lambda(s,-)=\beta s$ for both values of $s$.
\end{lemma}

\begin{proof}
Summing $x$, $W_\Lambda(s,u)=2(1+r\,su)(1+T_1T_2\,su+gT_1\,s+gT_2\,u)$. With $T_1T_2=\frac{64}{105}$, $gT_1=\frac{52}{21}$, $gT_2=\frac{13}5$, the second bracket equals $\frac{702}{105},\frac{54}{105},\frac{28}{105},-\frac{364}{105}$ at $(s,u)=(+,+),(-,+),(+,-),(-,-)$, and the first equals $\frac17,\frac{13}7,\frac{13}7,\frac17$. The products times $2$ are $\frac{468}{245},\frac{468}{245},\frac{104}{105},-\frac{104}{105}$.
\end{proof}

The two conditions on the leg are equivalent to $g^2(T_2^2-T_1^2)=1-T_1^2T_2^2$ and $\frac{1+r}{1-r}=\frac{1-T_1T_2}{g(T_1+T_2)}$; a single hidden vertex without the direct edge $su$ would need $g^2=-1$.

\begin{lemma}[XOR gadget]\label{lem:xor}
Let $U(a,b,c)$ have terminals $a,b,c$, an internal centre $u$ with field $h^*$, and a copy of $\Lambda$ from each of $a,b,c$ to $u$ ($7$ vertices, $9$ edges). Then $W_U(\sigma_a,\sigma_b,\sigma_c)=c_U\,[\sigma_a\sigma_b\sigma_c=1]$. The gadget is planar, with a drawing inside the triangle $abc$ that meets its boundary only at the corners.
\end{lemma}

\begin{proof}
$W_U=\sum_u(1+h^*u)\prod_iW_\Lambda(\sigma_i,u)=(1+h^*)\alpha^3+(1-h^*)\beta^3\sigma_a\sigma_b\sigma_c$, and $(1+h^*)\alpha^3=(1-h^*)\beta^3=2\alpha^3\beta^3/(\alpha^3+\beta^3)$. For the drawing put $u$ inside the triangle, the edges $iu$ as segments, and each leg vertex next to its segment. ($\alpha/\beta=27/14$, so $h^*=(14^3-27^3)/(14^3+27^3)$.)
\end{proof}

\begin{proposition}[Exact planar crossover]\label{prop:crossover}
Let $X$ be the union of $U(a_0,b_0,b_1)$, $U(b_1,a_0,a_1)$ and $U(a_1,b_1,b_2)$, sharing the named vertices ($17$ vertices, $27$ edges), with terminals $a_0,b_0,a_1,b_2$ and $b_1$ internal with field $0$. Then
\[
W_X(\sigma_{a_0},\sigma_{b_0},\sigma_{a_1},\sigma_{b_2})=c_U^3\,[\sigma_{a_1}=\sigma_{b_0}]\,[\sigma_{b_2}=\sigma_{a_0}].
\]
$X$ has a drawing in a closed disc $D$ that meets $\partial D$ exactly in the terminals, in the cyclic order $a_0,a_1,b_2,b_0$, so the two forced equalities join opposite terminals. In subgraph form, the sum of $\prod_{e\in F}t_e\prod_{v\in\odd(F),\,v\text{ internal}}h_v$ over the $F\subseteq E(X)$ whose set of odd terminals is $S$ equals $\kappa_X$ for $S\in\{\emptyset,\{a_0,b_2\},\{a_1,b_0\},\{a_0,b_0,a_1,b_2\}\}$ and $0$ for the other twelve sets $S$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:xor}, $W_X=c_U^3\sum_{b_1}[b_1=a_0b_0][a_1=a_0b_1][b_2=a_1b_1]$, writing vertices for their spins. The first factor fixes $b_1=a_0b_0$; then $a_1=b_0$ and $b_2=a_1b_1=a_0$. For the drawing put $b_0=(0,0)$, $b_1=(2,0)$, $b_2=(4,0)$, $a_0=(1,1)$, $a_1=(3,1)$; the triangles $b_0b_1a_0$, $a_0b_1a_1$, $b_1b_2a_1$ have disjoint interiors and their union is a trapezoid with boundary cycle $b_0,b_1,b_2,a_1,a_0$; draw each $U$ inside its triangle and push the boundary inwards near $b_1$ (Figure~\ref{fig:crossover}). For the subgraph form, expanding as in Lemma~\ref{lem:spin} gives $W_X(\sigma_T)=2^{13}\sum_{S\subseteq T}\hat W(S)\sigma^S$, where $\hat W(S)$ is the sum in the statement; and $c_U^3[\sigma_{a_1}=\sigma_{b_0}][\sigma_{b_2}=\sigma_{a_0}]=\frac{c_U^3}4(1+\sigma_{a_1}\sigma_{b_0})(1+\sigma_{a_0}\sigma_{b_2})$.
\end{proof}

This is ``three XORs make a swap'': $b_1=a_0b_0$, $a_1=a_0b_1$, $b_2=a_1b_1$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=2.3,every node/.style={font=\small}]
\coordinate (b0) at (0,0); \coordinate (b1) at (2,0); \coordinate (b2) at (4,0);
\coordinate (a0) at (1,1.55); \coordinate (a1) at (3,1.55);
\draw[black!20,line width=3pt,line join=round] (b0)--(b1)--(b2)--(a1)--(a0)--cycle;
\draw[black!20] (a0)--(b1)--(a1);
\foreach \A/\B/\C/\U in {a0/b0/b1/u1, b1/a0/a1/u2, a1/b1/b2/u3}{
  \coordinate (\U) at (barycentric cs:\A=1,\B=1,\C=1);
  \foreach \P in {\A,\B,\C}{
    \draw[densely dashed] (\P) -- (\U);
    \draw (\P) -- ($(\P)!0.5!16:(\U)$) -- (\U);
    \fill ($(\P)!0.5!16:(\U)$) circle (0.9pt);
  }
  \fill[green!50!black] (\U) circle (1.4pt);
}
\foreach \P/\l/\pos in {a0/a_0/above, a1/a_1/above, b0/b_0/below, b2/b_2/below}{\fill[blue!70!black] (\P) circle (1.8pt); \node[\pos] at (\P) {$\l$};}
\draw[red!70!black,fill=white,thick] (b1) circle (1.6pt); \node[below] at (b1) {$b_1$};
\end{tikzpicture}
\caption{The crossover $X$ of Proposition~\ref{prop:crossover}: three XOR gadgets $U$ (green centres, field $h^*$) in the triangles of a trapezoid. Each leg is a solid path through a leg vertex (field $g$, weights $T_1$, $T_2$) and a dashed direct edge (weight $r$); $b_1$ is internal with field $0$. The $3$-state crossover $X_3$ of Proposition~\ref{prop:crossover3} uses the same trapezoid with the affine gadget $R$ in each triangle.}\label{fig:crossover}
\end{figure}

\begin{remark}[Why fields]\label{rem:whyfields}
In a planar gadget without internal fields whose terminals $1,2,3,4$ lie on the outer face in this cyclic order, the terminal-parity weights $\hat W$ are, up to a common factor, the boundary spin correlations of a planar zero-field Ising model, and satisfy the Pfaffian identity $\hat W(\emptyset)\hat W(1234)=\hat W(12)\hat W(34)-\hat W(13)\hat W(24)+\hat W(14)\hat W(23)$ \cite{gbk78}. With $(1,2,3,4)=(a_0,a_1,b_2,b_0)$ the crossover would give $\kappa_X^2=-\kappa_X^2$. With fields the crossover is exact; no interpolation and no limit of gadget families is needed. We use this remark only as motivation.
\end{remark}

\paragraph{Perfect matchings.} A gadget with \emph{legs} (external edge ends at specified vertices) has the \emph{leg signature} $x\in\{0,1\}^{\text{legs}}\mapsto\sum_{F\subseteq E(\Gamma)}\prod_{e\in F}t_e\prod_{v\in\odd}h_v$, where the degree of $v$ counts the edges of $F$ and the legs at $v$ with $x=1$.

\begin{lemma}[Exactly-one gadget]\label{lem:exactlyone}
(a) The triangle $R$ on $p,q,r$ with weights $t_{pq}=-4$, $t_{pr}=t_{qr}=2$, no fields and one leg at each vertex has leg signature $-15$ on $000$, $0$ on the pattern $\{p,q\}$, $-6$ on $\{p,r\}$ and on $\{q,r\}$, and $0$ on patterns of odd size.
(b) A vertex $o$ with field $2$ and a pendant leaf $\ell$ with field $1$, $t_{o\ell}=-\frac12$, with any number of legs at $o$, has leg signature $0$ if an even number of legs is $1$ and $\frac32$ if an odd number is.
(c) For $d\ge2$ let $E_d$ consist of triangles $R_1,\dots,R_{d-1}$ as in (a), the gadget $O$ of (b), legs $1$ at $p_1$ and $i+1$ at $q_i$, and link edges $r_ip_{i+1}$ ($1\le i\le d-2$) and $r_{d-1}o$ of weight $\frac52$; let $E_1=O$ with its leg at $o$. Then $E_d$ has $3d-1$ vertices, $4d-3$ edges and maximum degree $3$, and its leg signature is $\kappa_d:=\frac32(-15)^{d-1}$ if exactly one leg is $1$, and $0$ otherwise.
\end{lemma}

\begin{proof}
(a) The vertices are field-free, so $\odd(F\cap E(R))$ must equal the leg pattern: $\emptyset\mapsto1+(-4)(2)(2)=-15$; $\{p,q\}\mapsto-4+2\cdot2=0$; $\{p,r\}\mapsto2+(-4)(2)=-6$, and likewise $\{q,r\}$. (b) Even: $1+(-\frac12)\cdot2\cdot1=0$. Odd: $2+(-\frac12)\cdot1=\frac32$. (c) Let $c_i\in\{0,1\}$ be the state of the link leaving $r_i$ and $c_0=x_1$. A nonzero weight forces the pattern $(c_{i-1},x_{i+1},c_i)$ at $R_i$ to be even and different from $(1,1,0)$, so $c_i=c_{i-1}+x_{i+1}$ as integers, and it forces $c_{d-1}=1$ at $O$. Hence exactly one $x_j=1$. Its weight: for $j\ge2$, $(-15)^{j-2}(-6\cdot\frac52)^{d-j+1}\cdot\frac32=\kappa_d$; for $j=1$, $(-6\cdot\frac52)^{d-1}\cdot\frac32=\kappa_d$.
\end{proof}

\begin{proposition}\label{prop:pmtoising}
Let $H$ be a graph without isolated vertices, with edge variables $x_e$. Let $H^\sharp$ be obtained by replacing every vertex $v$ by a copy of $E_{\deg v}$ and every edge $e=vw$ by an edge of weight $t_e=x_e$ joining the corresponding legs, with the constants of Lemma~\ref{lem:exactlyone} and all other fields $0$. Then
\[
I_{H^\sharp}=\Bigl(\prod_v\kappa_{\deg v}\Bigr)\,\PM_H(x),
\]
and $H^\sharp$ has $6|E(H)|-|V(H)|$ vertices, $9|E(H)|-3|V(H)|$ edges and maximum degree $3$.
\end{proposition}

\begin{proof}
Split $F=F_{\mathrm{out}}\sqcup F_{\mathrm{in}}$ with $F_{\mathrm{out}}\subseteq E(H)$. Summing over $F_{\mathrm{in}}$ gives at each $v$ the leg signature of $E_{\deg v}$ at the pattern of $F_{\mathrm{out}}$ around $v$, which is $\kappa_{\deg v}$ if exactly one edge of $F_{\mathrm{out}}$ meets $v$ and $0$ otherwise.
\end{proof}

\section{Planarization and grid layout}\label{sec:planarization}

\begin{proposition}[Planarization]\label{prop:planarize}
Let $H$ be drawn in the plane with $\mathrm{cr}$ crossings (edges are polygonal arcs avoiding the vertices, with finitely many crossing points, each a transversal crossing of exactly two edges). Insert at each crossing a copy of $X$, so that the two arcs of one edge end at $a_0$ and $b_2$ and those of the other at $a_1$ and $b_0$; make each of the $k_e+1$ arcs of an edge $e=uv$ with $k_e$ crossings an edge, the arc at $u$ with weight $t_e$ and the others with weight $1$; give the terminals field $0$ and keep $h_v$ on the vertices of $H$. The resulting planar graph $H'_X$ has $|V(H)|+17\,\mathrm{cr}$ vertices, $|E(H)|+29\,\mathrm{cr}$ edges, and
\[
I_{H'_X}=\kappa_X^{\mathrm{cr}}\,I_H.
\]
\end{proposition}

\begin{proof}
In the spin sum each copy of $X$ contributes $c_U^3$ and forces equal spins on opposite terminals (Proposition~\ref{prop:crossover}); a weight-$1$ edge contributes $2[\sigma=\sigma']$. So all terminals along $e$ carry $\sigma_v$, and the arc at $u$ contributes $1+t_e\sigma_u\sigma_v$. There are $\sum_ek_e=2\,\mathrm{cr}$ weight-$1$ arcs, so the spin sum of $H'_X$ is $c_U^{3\mathrm{cr}}2^{2\mathrm{cr}}$ times that of $H$, and by Lemma~\ref{lem:spin} $I_{H'_X}=2^{-17\mathrm{cr}}c_U^{3\mathrm{cr}}2^{2\mathrm{cr}}I_H=\kappa_X^{\mathrm{cr}}I_H$.
\end{proof}

The same construction with the $3$-state crossover $X_3$ of Section~\ref{sec:potts3}, in which consecutive terminals along an edge are identified instead of joined, gives a planar graph $H'_3$ (Proposition~\ref{prop:planarize3}). The following layout replaces any appeal to a general grid-minor theorem; its proof is in Appendix~\ref{app:layout}.

\begin{proposition}[Explicit grid models]\label{prop:layout}
Let $H$ have $m\ge1$ edges and no isolated vertices. There is a drawing of $H$, the \emph{port-track drawing}, with at most $m(m-1)$ crossings, all transversal, such that $H'_X\sqcup K_2$ and $H'_3\sqcup K_2$ are minors of $\Lambda_{30m}$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:field}(a), and (c) for $I_L$]
Drop isolated vertices of $H$; $I_H$ does not depend on their fields. Take the port-track drawing, with $\mathrm{cr}$ crossings, and give the extra edge $e_0$ of $H'_X\sqcup K_2$ the weight $\kappa_X^{-\mathrm{cr}}-1$ and both its end fields $1$; this multiplies $I$ by $1+t_{e_0}=\kappa_X^{-\mathrm{cr}}$. By Propositions~\ref{prop:planarize}, \ref{prop:layout} and Lemma~\ref{lem:fieldminors}, $I_H=I_{H'_X\sqcup K_2}$ is a projection of $I_{30m}$, with each variable used once; and $I_{30m}$ is a projection of $I_L$ for $L\ge30m$ (delete the other edges and drop isolated vertices). For $\PM_H$, apply this to $H^\sharp$ of Proposition~\ref{prop:pmtoising}, with $9|E(H)|-3|V(H)|$ edges, and fold the scalar $(\prod_v\kappa_{\deg v})^{-1}$ into the weight of $e_0$; for $H=K_{N,N}$, $30(9N^2-6N)=270N^2-180N$. The family is in $\VNP$ by Lemma~\ref{lem:member}, and Lemma~\ref{lem:template} with $a=2$ gives hardness and the bound.
\end{proof}

\begin{remark}[Precedent over $\R$]\label{rem:jerrum}
$I_G(\delta^2t,h/\delta)$ is a polynomial in $\delta$ whose constant term is $\sum_M\prod_{e\in M}t_e\prod_{v\in V(M)}h_v$, the sum over matchings $M$, since $2|F|\ge|\odd(F)|$ with equality exactly for matchings. Taking this constant term is a c-reduction, so over $\R$ the $\VNP$-hardness of $(I_L)$ under c-reductions already follows from Jerrum's completeness theorem for monomer--dimer polynomials of grids \cite[Thm.~3.3]{jerrum81}, whose crossover has constants in $\Q(2^{1/6},\sqrt5)$. Theorem~\ref{thm:field}(a) adds rational constants (so every field of characteristic $0$ and most positive characteristics), strict projections (so the border bound transfers), projections of $I_H$ for arbitrary $H$, and the quantitative bound.
\end{remark}

\section{Potts polynomials and the planar \texorpdfstring{$3$}{3}-state case}\label{sec:potts3}

In this section $q\ge2$ is an integer and $\mathrm{char}\,F=0$ unless stated otherwise. A Potts gadget and its signature are as in Section~\ref{sec:intro}; if the internal vertices of a gadget have no neighbours outside it, $P^{(q)}_G$ is the sum over the other colours with the factor $W_\Gamma(\sigma_T)$ inserted.

\begin{lemma}[Substitutions]\label{lem:subst}
In $P^{(q)}_G$, $y_e=1$ deletes $e$, and $y_e=0$ forces different colours at the ends of $e$. No constant value of $y_e$ contracts $e$: $P_G|_{y_e=c}=P_{G-e}+(c-1)P_{G/e}$, and for the triangle $uvw$ and $e=uv$, $P_{G-e}=q(y_{uw}+q-1)(y_{vw}+q-1)$ is not proportional to $P_{G/e}=q(y_{uw}y_{vw}+q-1)$. In the random-cluster form, contraction is the coefficient of $v_e$, not a projection.
\end{lemma}

\begin{proof}
Expand $y_e^{[\sigma_u=\sigma_v]}=1+(y_e-1)[\sigma_u=\sigma_v]$; the term with the bracket is $P_{G/e}$. Sum $\sigma_w$ last for the triangle.
\end{proof}

So Potts contraction needs a gadget, and hosts must be subdivided.

\begin{lemma}[Series gadgets]\label{lem:series}
Summing the middle vertices, in Boltzmann weights:
(i) the path $u-m-w$ with weights $1-\frac q2,1-\frac q2$ has signature $\frac{q^2}4[\sigma_u=\sigma_w]$;
(ii) the path $u-m_1-m_2-w$ with weights $1-\frac q2,1-\frac q2,y$ has signature $\frac{q^2}4\,y^{[\sigma_u=\sigma_w]}$;
(iii) the path $u-m_1-m_2-w$ with weights $2,2,1-q-\frac1{q+2}$ has signature $-(q+\frac1{q+2})[\sigma_u=\sigma_w]$.
\end{lemma}

\begin{proof}
With $y=1+v$, $\sum_m(1+a\delta_{um})(1+b\delta_{mw})=(q+a+b)+ab\,\delta_{uw}$; iterate. For (iii), $a=b=1$ gives $(q+2)+\delta$, and then $\sum_{m_2}((q+2)+\delta_{um_2})(1+c\,\delta_{m_2w})=(q+2)(q+c)+1+c\,\delta_{uw}=c\,\delta_{uw}$ for $c=-q-\frac1{q+2}$.
\end{proof}

For a graph $Q$ let $Q^{(3)}$ be $Q$ with every edge subdivided twice.

\begin{lemma}[Minors on subdivided hosts]\label{lem:pottsminor}
Let $H$ be a minor of $Q$ and let $Q'$ be a graph containing $Q^{(3)}$ as a subgraph. Then $P^{(q)}_H=\kappa\,P^{(q)}_{Q'}(\pi)$ for a projection $\pi$ with rational constants, in which every variable of $P^{(q)}_H$ is used exactly once, and some $\kappa\in\Q^\times$. The graph $\Lambda_L^{(3)}$ is a subgraph of $\Lambda_{3L-2}$.
\end{lemma}

\begin{proof}
Take branch sets $B_x$, spanning trees $T_x$ and edges $g_f$ as in Lemma~\ref{lem:fieldminors}. Edges of $Q'$ outside $Q^{(3)}$ get $y=1$. The subdivided copy of $g_f$ gets the weights of Lemma~\ref{lem:series}(ii) with $y=y_f$, the subdivided copy of a tree edge those of Lemma~\ref{lem:series}(iii), and every other subdivided edge $y=1$. Summing the subdivision vertices and using the equalities along the trees leaves one colour per $x\in V(H)$, the factors $y_f^{[\sigma_x=\sigma_{x'}]}$, and a nonzero scalar made of powers of $q$ (free vertices), $\frac{q^2}4$ and $-(q+\frac1{q+2})$.
\end{proof}

\begin{lemma}[Affine gadget, $q=3$]\label{lem:affine}
Let $R(a,b,c)$ have terminals $a$, $b$, $c$, internal vertices $m$, $m_{ab}$, $m_{bc}$, $m_{ca}$, edges $m_{ij}i$ and $m_{ij}j$ of weight $-\frac12$, edges $m_{ij}m$ of weight $-\frac{11}7$, and one edge $ab$ of weight $-\frac{128}{41}$ ($7$ vertices, $10$ edges). For $q=3$,
\[
W_R(\sigma_a,\sigma_b,\sigma_c)=c_3\,[\sigma_a+\sigma_b+\sigma_c\equiv0\bmod3],\qquad c_3=-\tfrac{4374}{343}=-\tfrac{2\cdot3^7}{7^3},
\]
that is, $c_3$ when the three colours are all equal or all distinct and $0$ when exactly two are equal. $R$ is planar with $a,b,c$ on the outer face.
\end{lemma}

\begin{proof}
Exact evaluation over the $3^4$ internal colourings for each terminal pattern (Appendix~\ref{app:checks}); by symmetry under permutations of the colours, the five equality patterns of $(\sigma_a,\sigma_b,\sigma_c)$ suffice. The relation $\sigma_a+\sigma_b+\sigma_c\equiv0$ is invariant under all permutations of $\F_3$, since $S_3$ is the affine group of $\F_3$.
\end{proof}

A single internal vertex joined to $a,b,c$ cannot do this over $\R$: it would need a weight $w$ with $w^2+3w+3=0$.

\begin{proposition}[Exact planar crossover, $q=3$]\label{prop:crossover3}
The union $X_3$ of $R(a_0,b_0,b_1)$, $R(b_1,a_0,a_1)$ and $R(a_1,b_1,b_2)$ ($17$ vertices, $30$ edges, drawn in the trapezoid of Proposition~\ref{prop:crossover}, $b_1$ internal) has signature $W_{X_3}=c_3^3\,[\sigma_{a_1}=\sigma_{b_0}][\sigma_{b_2}=\sigma_{a_0}]$.
\end{proposition}

\begin{proof}
In $\F_3$: $b_1=-(a_0+b_0)$, $a_1=-(b_1+a_0)=b_0$, $b_2=-(a_1+b_1)=a_0$.
\end{proof}

\begin{proposition}[Planarization, $q=3$]\label{prop:planarize3}
Let $G$ be drawn as in Proposition~\ref{prop:planarize} with $\mathrm{cr}$ crossings. Insert a copy of $X_3$ at each crossing as there; for an edge $e=uv$ let the arc at $u$ be an edge of weight $y_e$ ending at the first terminal, identify the exit terminal of each crossover with the entry terminal of the next, and the last exit terminal with $v$. The resulting planar graph $H'_3$ satisfies $P^{(3)}_{H'_3}=c_3^{3\mathrm{cr}}P^{(3)}_G$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:crossover3} all terminals along $e$ carry $\sigma_v$, and each crossover contributes $c_3^3$.
\end{proof}

\begin{proposition}[Reference-vertex projection]\label{prop:reference}
Let $q\ge2$ and let $H$ be a graph without isolated vertices, with edge variables $x_e$ and degrees $d_w$; put $K_w=\{0,2,3,\dots,d_w\}$. Let $G=G(H,q)$ have: reference vertices $r_1,\dots,r_{q-1}$, pairwise joined by edges of weight $0$; for every $e\in E(H)$ a vertex $v_e$, joined to $r_1,\dots,r_{q-2}$ with weight $0$ and to $r_{q-1}$ with weight $x_e$; for every $w\in V(H)$ and $k\in K_w$ a vertex $\tau_{w,k}$, joined to $r_1,\dots,r_{q-2}$ with weight $0$, to $r_{q-1}$ with weight $-3^{d_w-2k}$, and to $v_e$ for every edge $e$ at $w$ with weight $3$. Then
\[
P^{(q)}_G=q!\prod_w\kappa_w\cdot\PM_H(x),\qquad \kappa_w=\prod_{k\in K_w}\bigl(3^{d_w-1}-3^{d_w-2k+1}\bigr)\ne0.
\]
$G$ has $q-1+3|E(H)|$ vertices and $\binom{q-1}2+(q-1)|E(H)|+\sum_wd_w(q-1+d_w)$ edges.
\end{proposition}

\begin{proof}
The references take $q!$ colourings, all equivalent; fix one. The other vertices avoid the colours of $r_1,\dots,r_{q-2}$, so each has a spin $+$ (the colour of $r_{q-1}$) or $-$ (the remaining colour). The edge from $v_e$ to $r_{q-1}$ contributes $x_e^{[s_e=+]}$. For $\tau=\tau_{w,k}$, if $j$ of the edges at $w$ have $s_e=+$, then $\sum_{s_\tau}=-3^{d_w-2k}3^j+3^{d_w-j}$, which vanishes exactly when $j=k$. So the product over $k\in K_w$ vanishes unless $j=1$, where it equals $\kappa_w$. Hence only spin configurations with $\{e:s_e=+\}$ a perfect matching survive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}(b), and (c) for $P^{(3)}_L$ and $R^{(3)}_L$]
For $G$ with $m\ge1$ edges, drop isolated vertices (a factor $3$ each), take the port-track drawing and build $H'_3$ (Proposition~\ref{prop:planarize3}). By Proposition~\ref{prop:layout}, $H'_3\sqcup K_2$ is a minor of $\Lambda_{30m}$, so by Lemma~\ref{lem:pottsminor} $P^{(3)}_{H'_3\sqcup K_2}$ is a nonzero rational multiple of a projection of $P^{(3)}_L$ for every $L\ge90m-2$; and $P^{(3)}_{H'_3\sqcup K_2}=3(2+y_0)\,c_3^{3\mathrm{cr}}P^{(3)}_G$, $y_0$ the weight of the extra edge, which we set to $1$. For $\Per_N$: by Input~\ref{inp:unfold}, $\Per_N=\PM_H(x,1)$ for a graph $H$ of maximum degree $3$, without isolated vertices, with at most $5N^2-1$ edges. Proposition~\ref{prop:reference} with $q=3$ gives $P^{(3)}_{G(H,3)}=6\prod_w\kappa_w\cdot\PM_H$, and $G(H,3)$ has $1+2|E(H)|+\sum_wd_w(2+d_w)\le1+12|E(H)|\le60N^2-11$ edges. Apply the first part to $G(H,3)$: for every $L\ge90(60N^2-11)-2$, and so for every $L\ge5400N^2$, $3(2+y_0)\,c_3^{3\mathrm{cr}}\cdot6\prod_w\kappa_w\cdot\PM_H=\kappa'P^{(3)}_L(\pi)$, where $\kappa'\in\Q^\times$ is the scalar of Lemma~\ref{lem:pottsminor}, which does not depend on $y_0$. Choosing the constant $y_0$ so that the left-hand factor equals $\kappa'$ gives $\Per_N$ as a projection of $P^{(3)}_L$. Membership is Lemma~\ref{lem:member}; Lemma~\ref{lem:template} with $a=2$ gives hardness and the bound for $P^{(3)}_L$, and Lemma~\ref{lem:transfer} transfers it to $R^{(3)}_L$ with another constant, since $2L(L-1)$ is negligible against the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}(d)]
Every identity used is an identity of polynomials whose coefficients are rationals; if all constants have denominators prime to $p$, the identity holds over $\Z_{(p)}$ and, by reduction modulo $p$, over every field of characteristic $p$, with the projection constants reduced. What remains is that every constant that is inverted is a unit modulo $p$. Table~\ref{tab:primes} lists the constants: the field-Ising proof uses those of the first six rows, whose primes are $2,3,5,7,13,41,547$; the $3$-state proof uses those of the last six rows, whose primes are $2,3,5,7,41$. The $3$-state proof applies Proposition~\ref{prop:reference} only to graphs of maximum degree $3$, where $\kappa_w\in\{-8,-64,-5120\}$; at unbounded degree $\kappa_w$ vanishes modulo $p$ as soon as $d_w-1\ge\mathrm{ord}_p(9)$, which is why the degree reduction of Input~\ref{inp:unfold} comes first. Input~\ref{inp:valiant} needs $p\ne2$, and Input~\ref{inp:perm} holds for $\Per_N$ in every characteristic $\ne2$, with $N_0$ depending on $p$. Whether Theorem~\ref{thm:field} holds at the excluded primes is not settled here.
\end{proof}

\section{No planar Potts crossover for \texorpdfstring{$q\ge4$}{q >= 4}}\label{sec:obstruction}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Expanding $\prod_e(1+v_e\delta_e)$ over $A\subseteq E(\Gamma)$ and summing the internal colours gives $W_\Gamma=\sum_Av^Aq^{k'(A)}\delta_{\pi(A)}$, where $\pi(A)$ is the partition of the terminals by the components of $(V(\Gamma),A)$, $k'(A)$ is the number of components without terminals, and $\delta_\pi(\sigma)=1$ iff $\sigma$ is constant on the blocks of $\pi$. Two disjoint connected subgraphs of a plane graph cannot join $1$ to $3$ and $2$ to $4$ when the four lie in this order on the boundary of a common face (add a vertex in that face joined to the four terminals and apply the Jordan curve theorem). So $\pi(A)\ne13|24$, and $W_\Gamma$ lies in the span of the $14$ functions $\delta_\pi$, $\pi\ne13|24$. Now $\delta_\pi=\sum_{\pi'\ge\pi}\eps_{\pi'}$ (coarser or equal), and for $q\ge4$ all $15$ patterns occur, so the $15$ functions $\eps_\pi$, and with them the $15$ functions $\delta_\pi$, are linearly independent. By Möbius inversion on the interval $[1|2|3|4,\ 13|24]$, a Boolean lattice of rank $2$, the coefficient of $\delta_{13|24}$ in a function $\sum_\pi b_\pi\eps_\pi$ is $b_{13|24}-b_{13|2|4}-b_{1|3|24}+b_{1|2|3|4}$, which must vanish. For $c[\sigma_1=\sigma_3][\sigma_2=\sigma_4]=c\,\delta_{13|24}$ the left side is $c$. The span is a linear subspace, hence Zariski closed, and contains all scalar multiples of signatures.
\end{proof}

\begin{remark}\label{rem:obstruction}
(a) Additional terminals summed over are internal vertices, so they do not help; nor does a limit of rescaled gadget families. For $q=3$ the pattern $1|2|3|4$ does not occur and $\delta_{13|24}$ lies in the span of the non-crossing $\delta_\pi$, consistent with Proposition~\ref{prop:crossover3}.
(b) The proof shows that every planar signature lies in the span of the $\delta_\pi$ over partitions that are non-crossing for the cyclic order of the terminals on the face. A planar reduction for $q\ge4$ must therefore transport information other than a colour along a wire; in Section~\ref{sec:potts4} the transported objects are total spins of pairs of hidden strands.
\end{remark}

\section{Switch polynomials}\label{sec:switch}

In this section $\mathrm{char}\,F=0$. Let $V=(F^2)^{\otimes n}$ and let $\rho(\pi)$ send the tensor factor $i$ to position $\pi(i)$; then $\rho$ is a homomorphism and $\Tr\rho(\pi)=2^{c(\pi)}$, since $\rho(\pi)$ permutes the basis vectors $e_x$, $x\in\{0,1\}^n$, and fixes those constant on the cycles of $\pi$. For a transposition $\tau$ put
\[
P^\pm_\tau=\tfrac12(1\pm\rho(\tau)),\qquad W_\tau(y)=\tfrac{1+y}2+\tfrac{1-y}2\rho(\tau)=P^+_\tau+y\,P^-_\tau .
\]
$P^+$ and $P^-$ are complementary idempotents, of ranks $3$ (triplet) and $1$ (singlet) on the two strands of $\tau$; a switch with value $y$ multiplies the singlet part of its two strands by $y$. In particular $W(1)=1$, $W(-1)=\rho(\tau)$, $W(0)=P^+$ and $W_\tau(y)W_\tau(y')=W_\tau(yy')$.

\begin{lemma}[Trace form]\label{lem:traceform}
$\Sw_{n,\pi_0,\tau}(y)=\Tr_V\bigl[\rho(\pi_0)\,W_{\tau_1}(y_1)\cdots W_{\tau_m}(y_m)\bigr]$.
\end{lemma}

\begin{proof}
The term of the expanded product that takes $\frac{1-y_j}2\rho(\tau_j)$ exactly for $j\in S$ is
\[
\prod_{j\in S}\frac{1-y_j}2\prod_{j\notin S}\frac{1+y_j}2\cdot\rho(\pi_0\tau_S),
\]
and $\Tr\rho(\pi_0\tau_S)=2^{c(\pi_0\tau_S)}$.
\end{proof}

\begin{lemma}[Elementary operations]\label{lem:elementary}
(i) If the strands split into two sets, each preserved by $\pi_0$ and by every switch, then $\Sw$ is the product of the switch polynomials of the two parts. A strand fixed by $\pi_0$ and touched by no switch contributes the factor $2$; two strands fixed by $\pi_0$ with one switch of value $z$ between them contribute $\Tr W(z)=3+z$.
(ii) If a strand $r$ is fixed by $\pi_0$ and touched only by a block $G=W_{\tau_i}(y_i)\cdots W_{\tau_j}(y_j)$ of consecutive switches, then in the trace of Lemma~\ref{lem:traceform} the block $G$ may be replaced by its partial trace $\Tr_r[G]$, an operator on the other strands, the trace being taken over the other strands.
\end{lemma}

\begin{proof}
(i) The operator is a tensor product. (ii) $\Tr_V=\Tr_{\mathrm{rest}}\circ\Tr_r$, and $\Tr_r[XGY]=X\,\Tr_r[G]\,Y$ when $X$ and $Y$ act as the identity on the factor $r$.
\end{proof}

\paragraph{Pair bits.} For a pair $A=\{a,a'\}$ of strands put $P^0_A=P^-_{(a\,a')}$ (singlet, rank $1$ on the pair) and $P^1_A=P^+_{(a\,a')}$ (triplet, rank $3$). For disjoint pairs $A_1,\dots,A_k$ and $w:\{0,1\}^k\to F$, the operator $D_w=\sum_sw(s)\prod_iP^{s_i}_{A_i}$ is called \emph{classical} with weight function $w$.

\begin{lemma}\label{lem:classical}
$D_wD_{w'}=D_{ww'}$; a switch on the pair $A_i$ with value $x$ is classical with weight $x^{[s_i=0]}$; and the trace of $D_w$ over the $2k$ strands of the pairs is $\sum_s3^{|s|}w(s)$, where $|s|$ is the number of triplets.
\end{lemma}

\begin{proof}
The $P^{s_i}_{A_i}$ for different $i$ act on different tensor factors, and the products $\prod_iP^{s_i}_{A_i}$ are orthogonal idempotents with sum $1$ and trace $3^{|s|}$.
\end{proof}

So a pair of strands carries a classical bit, its total spin $0$ or $1$; a switch on the pair is a field on the bit; and the trace sums over bit configurations with multiplicity $3^{\#\text{triplets}}$. What is needed is an interaction between two bits.

\begin{lemma}[Three switches]\label{lem:three}
For strands $a,a',r$ and $y\ne3$ put $y'=\frac{3y-1}{3-y}$, $t(y)=yy'$, and $Y_{aa';r}(y)=W_{(a\,r)}(y)\,W_{(a'\,r)}(y')\,W_{(a\,r)}(y)$. On the three strands, with $\mathrm{Sym}_3$ the projector onto the symmetric tensors,
\[
Y_{aa';r}(y)=y\,P^0_{aa'}+\mathrm{Sym}_3+t(y)\,\bigl(P^1_{aa'}-\mathrm{Sym}_3\bigr).
\]
So $Y$ is diagonal in the total spin of the pair $\{a,a'\}$: it multiplies the singlet by $y$, and on the triplet it is $1$ on total spin $\frac32$ and $t(y)$ on total spin $\frac12$.
\end{lemma}

\begin{proof}
Extending scalars we may assume $\sqrt3\in F$. Every $\rho(\pi)$, hence every factor, is the identity on $\mathrm{Sym}_3(F^2)^{\otimes3}$, the four-dimensional space of total spin $\frac32$. Its complement $U$ is the isotypic component of the two-dimensional irreducible representation of $S_3$, so $U\cong S\otimes F^2$ with $\rho(\pi)$ acting as $\rho_S(\pi)\otimes1$. In Young's orthogonal basis $(e_s,e_t)$ of $S$, with $\rho_S((a\,a'))=\mathrm{diag}(-1,1)$, the other two transpositions are $\bigl(\begin{smallmatrix}1/2&\pm\sqrt3/2\\ \pm\sqrt3/2&-1/2\end{smallmatrix}\bigr)$, with opposite signs for $(a\,r)$ and $(a'\,r)$; and $e_s\otimes F^2$, $e_t\otimes F^2$ are the ranges of $P^0_{aa'}$ and $P^1_{aa'}-\mathrm{Sym}_3$. Hence on $S$
\[
W_{(a\,r)}(y)=\begin{pmatrix}\mu&\nu\\\nu&\lambda\end{pmatrix},\quad W_{(a'\,r)}(y')=\begin{pmatrix}\mu'&-\nu'\\-\nu'&\lambda'\end{pmatrix},\qquad \mu=\tfrac{3+y}4,\ \nu=\tfrac{\sqrt3(1-y)}4,\ \lambda=\tfrac{1+3y}4,
\]
and $\mu',\nu',\lambda'$ the same at $y'$; for $y'=\frac{3y-1}{3-y}$ one finds $\mu'=\frac2{3-y}$, $\nu'=\frac{\sqrt3(1-y)}{3-y}$, $\lambda'=\frac{2y}{3-y}$. The off-diagonal entry of the product is $\nu(\mu\mu'+\lambda\lambda')-\nu'(\nu^2+\mu\lambda)$; both terms equal $\frac{\sqrt3(1-y)(3+2y+3y^2)}{8(3-y)}$, so it vanishes. The $(1,1)$ entry is $\mu^2\mu'+\nu^2\lambda'-2\mu\nu\nu'=\frac{(3+y)^2-9(1-y)^2}{8(3-y)}=y$, and the determinant $y^2y'$ (each $W(z)$ has eigenvalues $1$ and $z$ on $S$) gives the $(2,2)$ entry $yy'=t(y)$.
\end{proof}

\begin{proposition}[Interaction gadget]\label{prop:gadget}
On five strands $a,a',b,b',r$, with $A=\{a,a'\}$ and $B=\{b,b'\}$, let
\[
G=Y_{A;r}(-5)\,Y_{A;r}(-\tfrac13)\,Y_{B;r}(\tfrac72)\,Y_{A;r}(-3)\,Y_{B;r}(-2)\,Y_{A;r}(\tfrac13),
\]
a product of $18$ switches (listed in Table~\ref{tab:gadget}). Then the partial trace over the ancilla $r$ is classical:
\[
\Tr_r[G]=\sum_{s,s'\in\{0,1\}}\omega(s,s')\,P^s_AP^{s'}_B,
\]
\[
\omega(0,0)=\tfrac{70}3,\qquad\omega(0,1)=\tfrac{614}3,\qquad\omega(1,0)=-\tfrac{28}3,\qquad\omega(1,1)=-\tfrac{2188}{15},
\]
and its interaction ratio is $\rho_G:=\frac{\omega(0,0)\omega(1,1)}{\omega(0,1)\omega(1,0)}=\frac{547}{307}$. In particular all four weights are nonzero and $\rho_G^j\ne1$ for every integer $j\ne0$.
\end{proposition}

\begin{proof}
$\Tr_r[G]$ is a $16\times16$ rational matrix; it was computed exactly from the $18$ switches and compared entry by entry with the right side (Appendix~\ref{app:checks}). Three of the weights can be checked by hand from Lemma~\ref{lem:three}. On the range of $P^0_A$ every factor $Y_{A;r}(y)$ is the scalar $y$, and likewise for $B$. So if at least one pair is a singlet, its factors are scalars, and the factors of the other pair act on that pair and $r$ through their product, which by Lemma~\ref{lem:three} is the product of the values $y$ on a singlet, and on a triplet is $1$ on total spin $\frac32$ and the product of the $t(y)$ on total spin $\frac12$; the partial traces over $r$ of the projectors onto total spin $\frac32$ and $\frac12$ of (triplet)$\otimes r$ are $\frac43$ and $\frac23$ times the identity. The singlet products are $(-5)(-\frac13)(-3)(\frac13)=-\frac53$ for $A$ and $\frac72\cdot(-2)=-7$ for $B$, and the $t$-products are $10\cdot\frac15\cdot5\cdot0=0$ for $A$ and $(-\frac{133}2)\cdot\frac{14}5=-\frac{931}5$ for $B$. Hence $\omega(0,0)=2\cdot(-\frac53)(-7)=\frac{70}3$, $\omega(0,1)=-\frac53\bigl(\frac43-\frac23\cdot\frac{931}5\bigr)=\frac{614}3$ and $\omega(1,0)=-7\cdot\frac43=-\frac{28}3$. The weight $\omega(1,1)$, where the factors of $A$ and $B$ do not commute, rests on the exact computation.
\end{proof}

\begin{remark}[How the gadget was found]
By Lemma~\ref{lem:three}, each block of factors on one pair acts on (triplet)$\otimes r$ as $1+u\,p$, with $p$ the projector onto total spin $\frac12$ and $u=t-1$; here $u=(1,-\frac{135}2,4,\frac95,-1)$ for the five blocks $A,B,A,B,A$. Requiring the partial trace to be scalar on triplet$\otimes$triplet imposes two polynomial conditions on the $u_i$, which leave a rational three-parameter family on which the interaction does not vanish identically; the values above came from a search over small rationals. None of this is used in the proof.
\end{remark}

\begin{proposition}[An ancilla is necessary]\label{prop:ancilla}
Let $g$ be a product of switches on the four strands of two pairs $A,B$ that is classical, $g=\sum \omega(s,s')P^s_AP^{s'}_B$. Then $\omega(1,1)=1$ and $\omega(0,0)=\omega(0,1)\omega(1,0)$; so its interaction ratio is $1$.
\end{proposition}

\begin{proof}
Extending scalars if necessary, Schur--Weyl duality decomposes $(F^2)^{\otimes4}$ into the sectors of total spin $0,1,2$, each a tensor product of a multiplicity space, the $S_4$-module $(2,2)$, $(3,1)$, respectively $(4)$, of dimension $2,3,1$, with an irreducible $SL_2$-module; every $\rho(\pi)$, hence every product of switches, acts as $g_0\otimes1$, $g_1\otimes1$, $g_2\otimes1$ on the three sectors. A transposition has eigenvalues $(1,-1)$, $(1,1,-1)$ and $(1)$ there, so every $W_\tau(y)$ satisfies $\det g_1=g_2\det g_0$, a multiplicative relation. A classical $g$ has $g_0=\mathrm{diag}(\omega(0,0),\omega(1,1))$ (singlet$\otimes$singlet and the spin-$0$ part of triplet$\otimes$triplet), $g_1=\mathrm{diag}(\omega(0,1),\omega(1,0),\omega(1,1))$, and $g_2=\omega(1,1)$; and $g_2=1$ for every product of switches, each $W_\tau(y)$ being the identity on total spin $2$. So $\omega(1,1)=1$ and $\omega(0,1)\omega(1,0)=\omega(0,0)$.
\end{proof}

\begin{proposition}\label{thm:pmswitch}
Let $H=(V,E)$ be a graph without isolated vertices, with degrees $d_w$ and variables $x_e$. There is a switch polynomial $\Sw_{n,\id,\tau}$ with $n$ even, $n\le6|E|+\sum_wd_w^2+3$, and $m=3|E|+18\sum_wd_w^2+1$, and a projection $\pi$ with constants in $\Q$, using every $x_e$ exactly once, such that $\PM_H(x)=\Sw_{n,\id,\tau}(\pi)$.
\end{proposition}

\begin{proof}
Let $\omega$ and $\rho_G$ be as in Proposition~\ref{prop:gadget} and $K_w=\{0,2,3,\dots,d_w\}$. Strands: a pair $M_e$ for every $e\in E$; a pair $T_{w,k}$ for every $w\in V$ and $k\in K_w$; and one strand $r_{w,k,e}$ for every $w$, $k\in K_w$ and edge $e$ at $w$. Switches, in blocks in any order, with $\pi_0=\id$: one switch on $M_e$ with value $x_e$; one switch on $T_{w,k}$ with the constant value $f_{w,k}=-3\,\omega(1,0)^k\omega(1,1)^{d_w-k}/(\omega(0,0)^k\omega(0,1)^{d_w-k})$; and for every $(w,k,e)$ the $18$ consecutive switches of $G$ with $A=T_{w,k}$, $B=M_e$, $r=r_{w,k,e}$. By Lemma~\ref{lem:traceform} $\Sw$ is the trace of the product; by Lemma~\ref{lem:elementary}(ii), applied to one ancilla after the other, each gadget block may be replaced by its partial trace, which is classical with weight $\omega(s_{T_{w,k}},s_{M_e})$ (Proposition~\ref{prop:gadget}); and the remaining switches are classical. By Lemma~\ref{lem:classical}, with bits $m_e$ and $s_{w,k}$,
\begin{gather*}
\Sw=\sum_m\prod_ex_e^{[m_e=0]}3^{[m_e=1]}\prod_{w,k}B_{w,k}(m),\\
B_{w,k}(m)=\sum_{s\in\{0,1\}}3^{[s=1]}f_{w,k}^{[s=0]}\prod_{e\text{ at }w}\omega(s,m_e)=f_{w,k}\,\omega(0,0)^j\omega(0,1)^{d_w-j}+3\,\omega(1,0)^j\omega(1,1)^{d_w-j},
\end{gather*}
where $j=j_w(m)$ is the number of edges at $w$ with $m_e=0$. By the choice of $f_{w,k}$, $B_{w,k}(m)=3\,\omega(1,0)^j\omega(1,1)^{d_w-j}(1-\rho_G^{\,j-k})$, which vanishes exactly when $j=k$. Hence $\prod_{k\in K_w}B_{w,k}(m)\ne0$ iff $j_w(m)=1$, and then it equals $\kappa'_{d_w}=\prod_{k\in K_w}3\omega(1,0)\omega(1,1)^{d_w-1}(1-\rho_G^{\,1-k})\ne0$. So only the $m$ for which $\{e:m_e=0\}$ is a perfect matching survive, and $\Sw=c\,\PM_H(x)$ with $c=\prod_w\kappa'_{d_w}\cdot3^{|E|-|V|/2}$ if $|V|$ is even; if $|V|$ is odd both sides vanish and we put $c=1$. Finally add two strands with one switch of value $\frac1c-3$ if the number of strands so far is even, and three strands, two of them with one switch of value $\frac1{2c}-3$, if it is odd (Lemma~\ref{lem:elementary}(i)). There are $2|E|+2\sum_wd_w+\sum_wd_w^2=6|E|+\sum_wd_w^2$ strands before the correction and $|E|+2|E|+18\sum_wd_w^2$ switches.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:switch}]
(a) is Proposition~\ref{thm:pmswitch}; for $K_{N,N}$, $|E|=N^2$ and $\sum_wd_w^2=2N^3$, and $6N^2+2N^3$ is even. (b) Membership is Lemma~\ref{lem:member}, hardness Input~\ref{inp:valiant}, and the bound follows from Lemma~\ref{lem:transfer} and Input~\ref{inp:perm}; since $n_N+m_N=O(N^3)$, it reads $\exp(c'(\log s)^2/(\log\log s)^2)$ in the instance size $s$. (c) is Propositions~\ref{prop:gadget} and~\ref{prop:ancilla}. All reductions are strict projections with rational constants; with Input~\ref{inp:sparse} the hard instances have $O(N)$ strands and switches.
\end{proof}

\begin{remark}[Equivalent forms]\label{rem:sixvertex}
Let $D$ be the $2$-in $2$-out digraph with one vertex per switch whose arcs are the strand segments between consecutive switches, closed up by $\pi_0$ (each cycle of $\pi_0$ through strands touched by no switch contributes a factor $2$). A choice of ``pass'' or ``exchange'' at every vertex is a transition system, its circuits correspond to the cycles of $\pi_0\tau_S$, and \eqref{eq:sw} is the vertex-weighted circuit-partition polynomial $\sum_P\prod_jw_j(P)\,z^{|P|}$ at $z=2$, with weight $\frac{1+y_j}2$ for pass and $\frac{1-y_j}2$ for exchange; this is a vertex-weighted version of the circuit-partition polynomial $\sum_k f_k(D)z^k$ ($f_k$ the number of partitions into $k$ circuits), which is Martin's polynomial \cite{martin77} up to a change of variable. Writing $2^{|P|}$ as the number of orientations of the circuits gives a six-vertex model on the underlying $4$-regular multigraph: at a vertex with in-arcs $i_1,i_2$ and out-arcs $o_1,o_2$ of $D$, the two arrow configurations in which $\{i_1,i_2\}$ or $\{o_1,o_2\}$ is incoming are compatible with both transitions and get weight $\frac{1+y}2+\frac{1-y}2=1$; the two in which $\{i_1,o_2\}$ or $\{i_2,o_1\}$ is incoming get $\frac{1+y}2$; and the two in which $\{i_1,o_1\}$ or $\{i_2,o_2\}$ is incoming get $\frac{1-y}2$. So one weight is the sum of the other two \cite{baxter82}. Theorem~\ref{thm:switch}(b) therefore applies to these families; every instance used has $\pi_0=\id$.
\end{remark}

\section{Planar \texorpdfstring{$4$}{4}-state Potts polynomials}\label{sec:potts4}

In this section $\mathrm{char}\,F=0$, $q=4$, and on $(F^4)^{\otimes k}$ we put $P_i=1-J_i/2$ ($J_i$ the all-ones matrix on site $i$), $D_i(y)=y^{\delta(\sigma_i,\sigma_{i+1})}=1+(y-1)\delta(\sigma_i,\sigma_{i+1})$ (diagonal) and $S_i=D_i(-1)$.

\begin{lemma}[Hidden strands]\label{lem:pauli}
Let $n=2k$, let $X_j,Z_j$ be the Pauli matrices $\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$, $\mathrm{diag}(1,-1)$ on factor $j$ of $(F^2)^{\otimes n}$, $A_j=X_jX_{j+1}$, $C_j=Z_jZ_{j+1}$ ($1\le j\le n-1$), and $\mathcal B$ the algebra they generate. Write a colour of site $i$ as $(a_i,b_i)\in\{0,1\}^2$, so $F^4=F^2\otimes F^2$ with Pauli matrices $X_{a_i},Z_{a_i},X_{b_i},Z_{b_i}$.
\begin{itemize}
\item[(a)] $\rho(s_j)=\frac12(1+A_j+C_j-A_jC_j)$ for the adjacent transposition $s_j=(j\ j{+}1)$; so $\rho(S_n)\subseteq\mathcal B$.
\item[(b)] $P_i=\frac12(1-X_{a_i}-X_{b_i}-X_{a_i}X_{b_i})$ and $S_i=\frac12(1-Z_{a_i}Z_{a_{i+1}}-Z_{b_i}Z_{b_{i+1}}-Z_{a_i}Z_{a_{i+1}}Z_{b_i}Z_{b_{i+1}})$.
\item[(c)] There is a unital algebra homomorphism $\psi:\mathcal B\to\mathrm{End}((F^4)^{\otimes k})$ with $\psi(A_{2i-1})=-X_{a_i}$, $\psi(C_{2i-1})=-X_{b_i}$, $\psi(A_{2i})=-Z_{b_i}Z_{b_{i+1}}$, $\psi(C_{2i})=-Z_{a_i}Z_{a_{i+1}}$, and $\Tr\psi(b)=\Tr b$ for all $b\in\mathcal B$.
\item[(d)] $\psi\rho(s_{2i-1})=P_i$ and $\psi\rho(s_{2i})=S_i$. So $\psi\circ\rho$ is a representation of $S_{2k}$ sending the adjacent transpositions to $P_1,S_1,P_2,\dots,S_{k-1},P_k$, with character $2^{c(\pi)}$, and for every switch polynomial with $n=2k$ strands
\[
\Sw_{n,\pi_0,\tau}(y)=\Tr\bigl[\psi\rho(\pi_0)\,\psi(W_{\tau_1}(y_1))\cdots\psi(W_{\tau_m}(y_m))\bigr].
\]
\end{itemize}
\end{lemma}

\begin{proof}
(a) On two factors, $\frac12(1+XX+ZZ-XXZZ)$ fixes $e_0e_0,e_1e_1$ and exchanges $e_0e_1,e_1e_0$. (b) The all-ones $4\times4$ matrix is $(1+X)\otimes(1+X)$, and $\delta(\sigma_i,\sigma_{i+1})=\frac14(1+Z_{a_i}Z_{a_{i+1}})(1+Z_{b_i}Z_{b_{i+1}})$.
(c) All $A_j,C_j$ square to $1$; the $A_j$ commute with each other, the $C_j$ commute with each other, and $A_j$, $C_l$ anticommute if $|j-l|=1$ and commute otherwise. For $\alpha,\gamma\in\F_2^{n-1}$ let $A^\alpha C^\gamma=\prod_jA_j^{\alpha_j}\prod_jC_j^{\gamma_j}$; then $(A^\alpha C^\gamma)(A^{\alpha'}C^{\gamma'})=(-1)^{\langle\gamma,\alpha'\rangle}A^{\alpha+\alpha'}C^{\gamma+\gamma'}$ with $\langle\gamma,\alpha'\rangle=\sum_{|j-l|=1}\gamma_j\alpha'_l$. Moreover $A^\alpha C^\gamma=\pm X^{d\alpha}Z^{d\gamma}$ with $(d\alpha)_i=\alpha_{i-1}+\alpha_i$, and $d:\F_2^{n-1}\to\F_2^n$ is injective; distinct Pauli strings are linearly independent, so the $A^\alpha C^\gamma$ form a basis of $\mathcal B$. The proposed images also square to $1$, the images of the $A_j$ commute with each other, likewise those of the $C_j$, and the image of $A_j$ anticommutes with that of $C_l$ exactly when $|j-l|=1$: for $j=2i-1$ and $l=2i'$, $X_{a_i}$ anticommutes with $Z_{a_{i'}}Z_{a_{i'+1}}$ iff $i\in\{i',i'+1\}$; for $j=2i$ and $l=2i'-1$, $Z_{b_i}Z_{b_{i+1}}$ anticommutes with $X_{b_{i'}}$ iff $i'\in\{i,i+1\}$; operators of equal parity commute. So the linear map defined on the basis by $A^\alpha C^\gamma\mapsto\psi(A)^\alpha\psi(C)^\gamma$ obeys the same product rule and is a unital homomorphism. Traces: $\Tr A^\alpha C^\gamma=2^n[\alpha=\gamma=0]$, and $\psi(A^\alpha C^\gamma)$ is, up to sign, the Pauli string with $X$-part $\alpha_{2i-1}$ on $a_i$ and $\gamma_{2i-1}$ on $b_i$ and $Z$-parts $d(\alpha_{\mathrm{even}})$ on the $b$'s and $d(\gamma_{\mathrm{even}})$ on the $a$'s, which is trivial only for $\alpha=\gamma=0$; and $\Tr1=4^k=2^n$.
(d) By (a)--(c), $\psi\rho(s_{2i-1})=\frac12(1-X_{a_i}-X_{b_i}-X_{a_i}X_{b_i})=P_i$ and $\psi\rho(s_{2i})=S_i$. The character is $\Tr\psi\rho(\pi)=\Tr\rho(\pi)=2^{c(\pi)}$, and the last formula is Lemma~\ref{lem:traceform} followed by $\Tr=\Tr\circ\psi$ on $\mathcal B$.
\end{proof}

\begin{remark}
The relations $e_j^2=2e_j$, $e_je_{j\pm1}e_j=e_j$ for $e_j=1-s_j$, that is, $e_{2i-1}=J_i/2$ and $e_{2i}=2\delta_{i,i+1}$, are the Temperley--Lieb relations at loop weight $2=\sqrt4$ \cite{tl71}. A second proof of the character identity evaluates the trace directly on one representative of each conjugacy class: if each $P_i$ occurs at most once in a word, only constant colour sequences contribute, so $\Tr w=2^{-\#P}\sum_\sigma\prod_{S_a\in w}(1-2[\sigma_a=\sigma_{a+1}])$, and the representatives built from consecutive strands give $2$ per even cycle and $4$ per pair of odd cycles.
\end{remark}

A \emph{word} on $k$ sites is a sequence $U=u_1\cdots u_M$ of letters $P_i$ ($1\le i\le k$) and $D_i(y)$ ($1\le i\le k-1$, $y$ a variable or a constant), read as the operator product. Let $p_i$ be the number of letters $P_i$ and assume $p_i\ne1$ for all $i$. The graph $\Gamma_U$ has vertices $v_{i,c}$, $c\in\Z/\max(p_i,1)$, for each site $i$. Read $U$ from left to right with a pointer $c_i$ per site, initially $0$: a letter $P_i$ adds an edge $v_{i,c_i}v_{i,c_i+1}$ of weight $-1$ and advances $c_i$; a letter $D_i(y)$ adds an edge $v_{i,c_i}v_{i+1,c_{i+1}}$ of weight $y$.

\begin{lemma}[Words are planar Potts polynomials]\label{lem:word}
$\Tr[U]=(-\frac12)^pP^{(4)}_{\Gamma_U}$ with $p=\sum_ip_i$, and $\Gamma_U\sqcup K_2$ is a minor of the box of side $2(M+k)+1$.
\end{lemma}

\begin{proof}
In $\Tr[u_1\cdots u_M]=\sum\prod_t\langle\sigma^{t-1}|u_t|\sigma^t\rangle$ over $\sigma^0,\dots,\sigma^{M-1}\in[4]^k$ ($\sigma^M=\sigma^0$), a diagonal letter forces $\sigma^{t-1}=\sigma^t$ and contributes $y^{\delta(\sigma_i,\sigma_{i+1})}$, and a letter $P_i$ forces equality at all sites but $i$ and contributes $\delta(\sigma^{t-1}_i,\sigma^t_i)-\frac12=-\frac12(-1)^{\delta(\sigma^{t-1}_i,\sigma^t_i)}$. So the colour of site $i$ is constant between cyclically consecutive letters $P_i$; these constants are the colours of the $v_{i,c}$.
Layout. Take the box $\{-R,\dots,R\}^2$, $R=M+k$, and the rings $R_i=\{\max(|x|,|y|)=M+i\}$, $1\le i\le k$. For $1\le t\le M$ put $q_{i,t}=(t-1,M+i)$ on the top side of $R_i$. If $u_t=P_i$, mark the ring edge from $q_{i,t}$ to $(t,M+i)$; if $u_t=D_i(y)$, take the box edge from $q_{i,t}$ to $q_{i+1,t}$. Removing the marked edges cuts $R_i$ into $p_i$ arcs (the whole ring if $p_i=0$). Orient $R_i$ so that $x$ increases along its top side; the arc after the $c$-th marked edge is the branch set of $v_{i,c}$, the arc after the last one, which wraps around, that of $v_{i,0}$. Then each marked edge joins the branch sets of $v_{i,c}$ and $v_{i,c+1}$, $q_{i,t}$ lies in the branch set of the vertex to which $c_i$ points when $u_t$ is read, and the chosen box edges are distinct. The edge from $(0,0)$ to $(1,0)$ lies inside all rings and gives $K_2$.
\end{proof}

\begin{proposition}[Switch polynomials are planar $4$-state Potts polynomials]\label{prop:swpotts}
Let $n=2k\ge2$, $\pi_0\in S_n$ and $\tau_1,\dots,\tau_m$ transpositions. For every $L\ge C_0(n^2+nm+1)$, $\Sw_{n,\pi_0,\tau}$ is a projection of $P^{(4)}_L$ with constants in $\Q$, every $y_j$ used exactly once.
\end{proposition}

\begin{proof}
If $n=2$, add two idle strands (a factor $4$, Lemma~\ref{lem:elementary}(i)); so let $n\ge4$. Write $\pi_0$ as a product of at most $n^2/2$ adjacent transpositions, and for each $j$ choose $g_j\in S_n$, a product of at most $2n$ adjacent transpositions, mapping $\{2,3\}$ onto the strands of $\tau_j$; then $W_{\tau_j}(y)=\rho(g_j)W_{(2\,3)}(y)\rho(g_j)^{-1}$ and $\psi(W_{(2\,3)}(y))=\frac{1+y}2+\frac{1-y}2S_1=D_1(y)$. Replacing every adjacent transposition by $P_i$ or $S_i=D_i(-1)$ (Lemma~\ref{lem:pauli}(d)) gives a word $U$ on $k$ sites with $\Sw$ (or $4\Sw$) $=\Tr[U]$, in which each $D_1(y_j)$ occurs once and all other diagonal letters have $y=-1$; if some $p_i=1$, append $P_iP_i=1$. The length is $M\le n^2/2+m(4n+1)+n$. By Lemma~\ref{lem:word}, $\Sw=c_1P^{(4)}_{\Gamma_U}$ with $c_1\in\Q^\times$, and $\Gamma_U\sqcup K_2$ is a minor of the box of side $L_1=2(M+k)+1$; by Lemma~\ref{lem:pottsminor}, $P^{(4)}_{\Gamma_U\sqcup K_2}=c_2P^{(4)}_L(\pi)$ for every $L\ge3L_1-2$, with $c_2\in\Q^\times$. Since $P^{(4)}_{\Gamma_U\sqcup K_2}=4(3+y_0)P^{(4)}_{\Gamma_U}$, $y_0$ the weight of the extra edge, putting $y_0=c_1c_2/4-3$ gives $\Sw=P^{(4)}_L(\pi')$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:potts4}]
(a) is Proposition~\ref{prop:swpotts}. (b) Proposition~\ref{thm:pmswitch} gives $\PM_H=\Sw_{n,\id,\tau}(\pi)$ with $n,m\le18(|E|+\sum_wd_w^2)+3$, and (a) applies; for $K_{N,N}$, $|E|+\sum_wd_w^2=N^2+2N^3$. (c) Membership is Lemma~\ref{lem:member}; Lemma~\ref{lem:template} with $a=6$ gives hardness and the bound for $P^{(4)}_L$, and Lemma~\ref{lem:transfer} gives it for $R^{(4)}_L$. With Input~\ref{inp:sparse} the hard instances satisfy $L\le CN^2$.
\end{proof}

\begin{remark}
The edge weight $y=-1$ is special. In the Temperley--Lieb algebra with loop weight $\sqrt q$, generated by $e_{2i}=\sqrt q\,\delta(\sigma_i,\sigma_{i+1})$ and $e_{2i-1}=J_i/\sqrt q$, the elements $1+\frac v{\sqrt q}e_j$ satisfy the braid relation $g_1g_2g_1=g_2g_1g_2$ exactly when $v^2+qv+q=0$ (expand both sides with $e_j^2=\sqrt q\,e_j$ and $e_je_{j\pm1}e_j=e_j$). The roots are rational only for $q=4$, where $v=-2$, a spatial bond has $y=1+v=-1$, and the generators are involutions. For $q\ge5$ the roots lie in $\Q(\sqrt{q(q-4)})$, the braid group acts through the Temperley--Lieb algebra rather than through a symmetric group, and we do not know how to build bits and interactions from it (Section~\ref{sec:open}).
\end{remark}

\section{Replica moments}\label{sec:replica}

\begin{proposition}[Moments as Potts polynomials]\label{prop:moments}
The identities of Theorem~\ref{thm:replica}(i)--(ii) hold for every graph $G$.
\end{proposition}

\begin{proof}
We have $\E Z^r=\sum_{\sigma^1,\dots,\sigma^r}\prod_e\E\exp(\beta J_eS_e)$, where $S_e=\sum_{a\le r}\sigma^a_u\sigma^a_v$ for $e=uv$. For Gaussian couplings $\E\exp(\beta JS)=\exp(\beta^2aS^2/2)$, for $\pm J$ couplings it is $\cosh(KS)$. For $r=1$, $S^2=1$. For $r=2$, $S^2=4$ if $\tau_u=\tau_v$ and $0$ otherwise, where $\tau=\sigma^1\sigma^2$, and $\sigma^1$ is free. For $r=3$, $S^2=9$ if the three bond products $\sigma^a_u\sigma^a_v$ agree and $1$ otherwise; they agree iff $(\sigma^1\sigma^2,\sigma^1\sigma^3)\in\{\pm1\}^2$ takes the same value at $u$ and $v$, a $4$-valued spin; $\sigma^1$ is free. With $\cosh3K=\cosh K\cdot(\cosh3K/\cosh K)$ this gives all six identities.
\end{proof}

Georges, Hansel, Le Doussal and Maillard \cite[eqs.~(24)--(26), p.~7]{ghlm87} write the $n$-th moment with Gaussian couplings as an $n$-colour Ashkin--Teller model and prove $Z_{AT}^{(n)}(K_2=K_4=K)=2^{-N}Z_{AT}^{(n+1)}(K_2=0,K_4=K)$; for $n=2$ the left side is the $4$-state Potts model \cite[\S2.2, p.~3]{ghlm87}, so their identity contains the case $r=3$ of Proposition~\ref{prop:moments}(i) in substance.

\begin{lemma}[The planar second moment is in $\VBP$]\label{lem:p2vbp}
Let $\mathrm{char}\,F\ne2$. For every planar graph $G$, $P^{(2)}_G(u)$ has an algebraic branching program of size polynomial in $|V(G)|+|E(G)|$. In particular $(P^{(2)}_{\Lambda_L})_L$ lies in $\VBP$.
\end{lemma}

\begin{proof}
For edge weights $a_e,b_e$ let $E_G(a,b)=\sum_F\prod_{e\in F}b_e\prod_{e\notin F}a_e$, the sum over the edge sets $F$ in which every vertex has even degree. Writing $u^{[\tau=\tau']}=\frac12((u+1)+(u-1)\tau\tau')$ and expanding as in Lemma~\ref{lem:spin} gives $P^{(2)}_G(u)=2^{|V|-|E|}E_G(u+1,u-1)$. Splitting a vertex of degree $\ge4$ into two adjacent vertices, each taking consecutive edges in the rotation, with $a=b=1$ on the new edge, preserves $E_G$ and planarity; so we may assume maximum degree $3$. Let $G^\flat$ have one port $p_{v,e}$ per incidence; at a vertex of degree $3$ a centre joined to its three ports and the edge between two of them, at a vertex of degree $2$ the edge between its ports, at a vertex of degree $1$ a pendant vertex at its port, all of weight $1$; and for each edge $e=vw$ the path $p_{v,e}-z_e-z'_e-p_{w,e}$ with weights $b_e$, $a_e$, $1$. In a perfect matching of $G^\flat$ either the middle edge $z_ez'_e$ is used and both ports of $e$ are matched inside their vertex gadgets ($e\notin F$, weight $a_e$), or the two outer edges are used ($e\in F$, weight $b_e$); and a vertex gadget whose ports outside $F$ are to be matched internally has exactly one completion if an even number of its ports lie on edges of $F$, and none otherwise, as in \cite[proof of Thm.~3(ii)]{pei26}. So $\PM(G^\flat)=E_G(a,b)$, $G^\flat$ is planar, and Input~\ref{inp:fkl} gives a polynomial-size skew circuit, hence an ABP, with inputs the affine forms $u_e\pm1$ and constants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:replica}]
(i), (ii) are Proposition~\ref{prop:moments}. (iii) The second moment is Lemma~\ref{lem:p2vbp}; the third is Theorem~\ref{thm:potts4}(c). (iv) is Theorem~\ref{thm:nonplanar} with $q=2$ and $q=4$.
\end{proof}

\section{Non-planar hosts}\label{sec:nonplanar}

\begin{lemma}[Two-layer layout]\label{lem:twolayer}
Every graph $H$ with $n$ vertices and $m$ edges is a minor of a graph $Q$ such that $Q^{(3)}$ is a subgraph of the slab $\{0,\dots,3m\}\times\{0,\dots,3n+1\}\times\{0,1\}$.
\end{lemma}

\begin{proof}
Number the vertices $v_1,\dots,v_n$ and edges $e_1,\dots,e_m$, and let $e_j$ have ends $v_u,v_w$ with $u<w$. The vertices of $Q$ are $R_{i,j}=(3j,3i,0)$ for $i\le n$, $j\le m$, and $S_{j,b}=(3j,3b,1)$ for $u\le b\le w$ when $e_j=v_uv_w$. The edges of $Q$ are $R_{i,j}R_{i,j+1}$, $S_{j,b}S_{j,b+1}$, $R_{u,j}S_{j,u}$ and $R_{w,j}S_{j,w}$. Realize the first two kinds by the straight grid paths of length $3$ (interior points with exactly one coordinate $\not\equiv0\pmod 3$), the third by $(3j,3u,0)-(3j,3u-1,0)-(3j,3u-1,1)-(3j,3u,1)$ and the fourth by $(3j,3w,0)-(3j,3w+1,0)-(3j,3w+1,1)-(3j,3w,1)$. Interior points of distinct paths are distinct: row paths have $y\equiv0$ and $x\not\equiv0$ in layer $0$; segment paths have $x\equiv0$ and $3u<y<3w$ in layer $1$; the vertical connectors of $e_j$ have $x=3j$ and $y=3u-1$ or $y=3w+1$, outside the range of the segment of $e_j$ and of every row. For the minor, let the branch set of $v_i$ be its row together with the segments, and the lower connectors, of the edges whose lower end is $v_i$; the upper connector of $e_j$ joins the branch sets of $v_u$ and $v_w$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nonplanar}]
By Lemmas~\ref{lem:twolayer} and~\ref{lem:pottsminor}, $P^{(q)}_H$ is a nonzero rational multiple of a projection of $P^{(q)}$ on every graph containing that slab, in particular on $\Lambda_L\times\{0,1\}$ for $L\ge\max(3m+1,3n+2)$, and on boxes of $\Z^d$ of side $L$, $d\ge3$. For $\Per_N$ apply this to $G(K_{N,N},q)\sqcup K_2$ of Proposition~\ref{prop:reference}, with $3N^2+q+1$ vertices and $2N^3+3(q-1)N^2+\binom{q-1}2+1$ edges, and absorb the scalar into the weight of the extra edge, which contributes $q(q-1+y_0)$; then $3(n+m)+2\le6N^3+9qN^2+2q^2+11$. Membership is Lemma~\ref{lem:member}, and Lemma~\ref{lem:template} with $a=3$ gives hardness and the bound.
\end{proof}

\section{Open problems}\label{sec:open}

\begin{enumerate}
\item \emph{Planar $q\ge5$.} Is $(P^{(q)}_L)_L$ $\VNP$-hard under p-projections on boxes of $\Z^2$ for fixed $q\ge5$? Theorem~\ref{thm:obstruction} rules out crossovers, and the symmetric-group mechanism of Section~\ref{sec:potts4} is specific to $q=4$.
\item \emph{Excluded characteristics.} Do Theorem~\ref{thm:field}(a) and (b) hold at the primes $2,3,5,7,13,41,547$, respectively $2,3,5,7,41$, at which our constants fail? Which characteristics does the switch-polynomial route of Theorems~\ref{thm:switch} and~\ref{thm:potts4} allow? Its constants need finitely many primes inverted at bounded degree, and $\rho_G^j\ne1$ for $|j|$ up to the maximum degree, which Input~\ref{inp:unfold} keeps at $3$; we have not determined the resulting set.
\item \emph{$\F_2$ and small fields.} Over $\F_2$ even the zero-field picture differs: in characteristic $2$ the even-subgraph polynomial has polynomial-size ABPs on every graph \cite[Remark~7.1]{pei26}. What is the complexity of $I_L$ and of $P^{(3)}_L$ over $\F_2$ and $\F_3$?
\item \emph{A common field.} Is $I_L(t,h\mathbf 1)$, with one variable $h$ for all sites, $\VNP$-hard on boxes of $\Z^2$?
\item \emph{Higher moments.} Is the $r$-th moment $\E Z^r$ of the two-dimensional EA partition function, in its natural bond variables, $\VNP$-hard for $r\ge4$?
\item \emph{Exponents.} Transfer matrices give circuits of size $2^{O(L)}$ for all these families on $\Lambda_L$, against the lower bound $\exp(\Omega((\log L)^2/(\log\log L)^2))$.
\end{enumerate}

\paragraph{Acknowledgment and AI assistance.}
This note answers two questions left open in our earlier note \cite{pei26}, on site fields and on Potts models, which were prompted by OpenAI's November 2026 manuscripts on Euclidean tensor geometry \cite{oai379c,oai379d}. Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\appendix

\section{The port-track layout}\label{app:layout}

This appendix proves Proposition~\ref{prop:layout}.

\paragraph{Blocks.} A \emph{block} is a $15\times15$ piece of the grid with local coordinates $(x,y)\in\{0,\dots,14\}^2$, \emph{centre} $(7,7)$ and \emph{side midpoints} $\mathsf L=(0,7)$, $\mathsf T=(7,14)$, $\mathsf R=(14,7)$, $\mathsf B=(7,0)$. A \emph{grid model} of a graph $K$ in a grid consists of pairwise disjoint vertex sets $B(x)$, $x\in V(K)$, each inducing a connected subgraph, and for each edge $f=xy$ of $K$ a grid path from $B(x)$ to $B(y)$ whose interior avoids all branch sets, the interiors of distinct paths being disjoint. Absorbing each path except its last edge into $B(x)$ shows that $K$ is then a minor of the grid.

\begin{lemma}[Block models]\label{lem:blocks}
The crossovers $X$ and $X_3$ have grid models in a block, together with four further paths, disjoint from the model and from each other, that join $B(a_0)$, $B(a_1)$, $B(b_2)$, $B(b_0)$ to the side midpoints $\mathsf L$, $\mathsf T$, $\mathsf R$, $\mathsf B$.
\end{lemma}

\begin{proof}
The models are drawn exactly in Figure~\ref{fig:blocks}; the coordinates can be read off the grid. That they are grid models with the stated exits (branch sets connected and pairwise disjoint, consecutive path points adjacent, path ends in the right branch sets, interiors disjoint from each other and from all branch sets, the multiset of path end pairs equal to the edge multiset of the gadget) was checked exactly by computer (Appendix~\ref{app:checks}).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.42]
\foreach \x in {0,...,14} \foreach \y in {0,...,14} \fill[black!18] (\x,\y) circle (0.06);
\draw[thin] (2,4) -- (2,6);
\draw[thin] (2,6) -- (2,8);
\draw[thin] (3,4) -- (3,8);
\draw[thin] (2,4) -- (1,4) -- (1,3);
\draw[thin] (1,3) -- (1,1);
\draw[thin] (2,4) -- (2,1) -- (1,1);
\draw[thin] (3,4) -- (3,2);
\draw[thin] (3,2) -- (3,1);
\draw[thin] (3,4) -- (4,4) -- (4,1);
\draw[thin] (6,4) -- (6,2);
\draw[thin] (6,2) -- (6,1);
\draw[thin] (7,4) -- (7,1);
\draw[thin] (6,4) -- (5,4) -- (5,6);
\draw[thin] (5,6) -- (5,8);
\draw[thin] (6,4) -- (6,8);
\draw[thin] (7,4) -- (8,4) -- (8,6);
\draw[thin] (8,6) -- (8,8);
\draw[thin] (7,4) -- (7,8);
\draw[thin] (10,4) -- (10,6);
\draw[thin] (10,6) -- (10,8);
\draw[thin] (10,4) -- (9,4) -- (9,8);
\draw[thin] (10,4) -- (10,2);
\draw[thin] (10,2) -- (10,1);
\draw[thin] (11,4) -- (11,1);
\draw[thin] (11,4) -- (11,6) -- (12,6);
\draw[thin] (12,6) -- (13,6) -- (13,5);
\draw[thin] (11,4) -- (13,4) -- (13,5);
\draw[densely dashed,black!55] (2,8) -- (0,8) -- (0,7);
\draw[densely dashed,black!55] (7,8) -- (7,14);
\draw[densely dashed,black!55] (13,5) -- (14,5) -- (14,7);
\draw[densely dashed,black!55] (1,1) -- (1,0) -- (7,0);
\fill[blue!70!black] (1,1) circle (0.20);
\draw[line width=2.2pt,red!70!black] (3,1) -- (11,1);
\fill[red!70!black] (3,1) circle (0.20);
\fill[red!70!black] (4,1) circle (0.20);
\fill[red!70!black] (5,1) circle (0.20);
\fill[red!70!black] (6,1) circle (0.20);
\fill[red!70!black] (7,1) circle (0.20);
\fill[red!70!black] (8,1) circle (0.20);
\fill[red!70!black] (9,1) circle (0.20);
\fill[red!70!black] (10,1) circle (0.20);
\fill[red!70!black] (11,1) circle (0.20);
\fill[blue!70!black] (13,5) circle (0.20);
\draw[line width=2.2pt,blue!70!black] (2,8) -- (6,8);
\fill[blue!70!black] (2,8) circle (0.20);
\fill[blue!70!black] (3,8) circle (0.20);
\fill[blue!70!black] (4,8) circle (0.20);
\fill[blue!70!black] (5,8) circle (0.20);
\fill[blue!70!black] (6,8) circle (0.20);
\draw[line width=2.2pt,blue!70!black] (7,8) -- (10,8);
\fill[blue!70!black] (7,8) circle (0.20);
\fill[blue!70!black] (8,8) circle (0.20);
\fill[blue!70!black] (9,8) circle (0.20);
\fill[blue!70!black] (10,8) circle (0.20);
\draw[line width=2.2pt,green!50!black] (2,4) -- (3,4);
\fill[green!50!black] (2,4) circle (0.16);
\fill[green!50!black] (3,4) circle (0.16);
\draw[line width=2.2pt,green!50!black] (6,4) -- (7,4);
\fill[green!50!black] (6,4) circle (0.16);
\fill[green!50!black] (7,4) circle (0.16);
\draw[line width=2.2pt,green!50!black] (10,4) -- (11,4);
\fill[green!50!black] (10,4) circle (0.16);
\fill[green!50!black] (11,4) circle (0.16);
\fill[black] (2,6) circle (0.16);
\fill[black] (1,3) circle (0.16);
\fill[black] (3,2) circle (0.16);
\fill[black] (6,2) circle (0.16);
\fill[black] (5,6) circle (0.16);
\fill[black] (8,6) circle (0.16);
\fill[black] (10,6) circle (0.16);
\fill[black] (10,2) circle (0.16);
\fill[black] (12,6) circle (0.16);
\node[left=1pt,font=\scriptsize] at (0,7) {$a_0$};
\node[above=1pt,font=\scriptsize] at (7,14) {$a_1$};
\node[right=1pt,font=\scriptsize] at (14,7) {$b_2$};
\node[below=1pt,font=\scriptsize] at (7,0) {$b_0$};
\node[below=1pt,font=\scriptsize] at (9.5,1) {$b_1$};
\end{tikzpicture}\hspace{0.8cm}
\begin{tikzpicture}[scale=0.42]
\foreach \x in {0,...,14} \foreach \y in {0,...,14} \fill[black!18] (\x,\y) circle (0.06);
\draw[thin] (2,4) -- (2,8);
\draw[thin] (2,4) -- (2,1);
\draw[thin] (3,1) -- (2,1);
\draw[thin] (3,1) -- (4,1);
\draw[thin] (4,5) -- (5,5) -- (5,1);
\draw[thin] (4,5) -- (4,8);
\draw[thin] (2,4) -- (3,4);
\draw[thin] (3,1) -- (3,4);
\draw[thin] (4,5) -- (4,4) -- (3,4);
\draw[thin] (2,8) -- (1,8) -- (1,1) -- (2,1);
\draw[thin] (7,4) -- (7,1);
\draw[thin] (7,4) -- (7,8);
\draw[thin] (8,8) -- (7,8);
\draw[thin] (8,8) -- (9,8);
\draw[thin] (9,4) -- (9,8);
\draw[thin] (9,4) -- (9,1);
\draw[thin] (7,4) -- (8,4);
\draw[thin] (8,8) -- (8,4);
\draw[thin] (9,4) -- (8,4);
\draw[thin] (6,1) -- (6,8);
\draw[thin] (11,4) -- (11,8);
\draw[thin] (11,4) -- (11,1);
\draw[thin] (12,1) -- (11,1);
\draw[thin] (12,1) -- (13,1);
\draw[thin] (13,4) -- (13,1);
\draw[thin] (13,4) -- (13,8);
\draw[thin] (11,4) -- (12,4);
\draw[thin] (12,1) -- (12,4);
\draw[thin] (13,4) -- (12,4);
\draw[thin] (10,8) -- (10,1);
\draw[densely dashed,black!55] (2,8) -- (2,9) -- (0,9) -- (0,7);
\draw[densely dashed,black!55] (9,8) -- (9,9) -- (7,9) -- (7,14);
\draw[densely dashed,black!55] (13,1) -- (14,1) -- (14,7);
\draw[densely dashed,black!55] (2,1) -- (2,0) -- (7,0);
\fill[blue!70!black] (2,1) circle (0.20);
\draw[line width=2.2pt,red!70!black] (4,1) -- (11,1);
\fill[red!70!black] (4,1) circle (0.20);
\fill[red!70!black] (5,1) circle (0.20);
\fill[red!70!black] (6,1) circle (0.20);
\fill[red!70!black] (7,1) circle (0.20);
\fill[red!70!black] (8,1) circle (0.20);
\fill[red!70!black] (9,1) circle (0.20);
\fill[red!70!black] (10,1) circle (0.20);
\fill[red!70!black] (11,1) circle (0.20);
\fill[blue!70!black] (13,1) circle (0.20);
\draw[line width=2.2pt,blue!70!black] (2,8) -- (7,8);
\fill[blue!70!black] (2,8) circle (0.20);
\fill[blue!70!black] (3,8) circle (0.20);
\fill[blue!70!black] (4,8) circle (0.20);
\fill[blue!70!black] (5,8) circle (0.20);
\fill[blue!70!black] (6,8) circle (0.20);
\fill[blue!70!black] (7,8) circle (0.20);
\draw[line width=2.2pt,blue!70!black] (9,8) -- (13,8);
\fill[blue!70!black] (9,8) circle (0.20);
\fill[blue!70!black] (10,8) circle (0.20);
\fill[blue!70!black] (11,8) circle (0.20);
\fill[blue!70!black] (12,8) circle (0.20);
\fill[blue!70!black] (13,8) circle (0.20);
\fill[green!50!black] (3,4) circle (0.16);
\fill[black] (2,4) circle (0.16);
\fill[black] (3,1) circle (0.16);
\fill[black] (4,5) circle (0.16);
\fill[green!50!black] (8,4) circle (0.16);
\fill[black] (7,4) circle (0.16);
\fill[black] (8,8) circle (0.16);
\fill[black] (9,4) circle (0.16);
\fill[green!50!black] (12,4) circle (0.16);
\fill[black] (11,4) circle (0.16);
\fill[black] (12,1) circle (0.16);
\fill[black] (13,4) circle (0.16);
\node[left=1pt,font=\scriptsize] at (0,7) {$a_0$};
\node[above=1pt,font=\scriptsize] at (7,14) {$a_1$};
\node[right=1pt,font=\scriptsize] at (14,7) {$b_2$};
\node[below=1pt,font=\scriptsize] at (7,0) {$b_0$};
\node[below=1pt,font=\scriptsize] at (9.5,1) {$b_1$};
\end{tikzpicture}
\caption{Grid models of the crossovers in a $15\times15$ block: $X$ (left) and $X_3$ (right). Thick lines and large dots are branch sets (blue: terminals $a_0,a_1,b_0,b_2$; red: $b_1$; green: the centres $u$ of the three XOR gadgets, respectively the centres $m$ of the three affine gadgets; black: leg vertices, respectively the vertices $m_{ij}$), thin lines are model paths, and dashed lines are the exits to the side midpoints $\mathsf L,\mathsf T,\mathsf R,\mathsf B$ ($a_0\to\mathsf L$, $a_1\to\mathsf T$, $b_2\to\mathsf R$, $b_0\to\mathsf B$).}\label{fig:blocks}
\end{figure}

\paragraph{Port-track drawing.} Let $H$ have vertices $v_1,\dots,v_n$ and edges $e_1,\dots,e_m$, $m\ge1$, without isolated vertices. List the incidences $(v_i,e_j)$ in lexicographic order of $(i,j)$ and give the $k$-th one the \emph{port column} $k\in\{1,\dots,2m\}$; the ports of $v$ form an interval $I_v$. The edge $e_j$ has ports $\lambda_j<\rho_j$, and $\mathrm{own}(c)$ is the edge whose port is $c$. The blocks $B(c,r)=[15(c-1),15c-1]\times[15r,15r+14]$, $1\le c\le2m$, $0\le r\le m$, lie in $\Lambda_{30m}$. The \emph{route} of $e_j$ visits in order: $B(\lambda_j,0)$ (from the centre, leaving at $\mathsf T$); $B(\lambda_j,r)$ for $1\le r<j$ ($\mathsf B\to\mathsf T$); $B(\lambda_j,j)$ ($\mathsf B\to\mathsf R$); $B(c,j)$ for $\lambda_j<c<\rho_j$ ($\mathsf L\to\mathsf R$); $B(\rho_j,j)$ ($\mathsf L\to\mathsf B$); $B(\rho_j,r)$ for $j>r\ge1$ ($\mathsf T\to\mathsf B$); and $B(\rho_j,0)$ (from $\mathsf T$ to the centre). Let $\mathrm{Cross}=\{(c,r):1\le r\le m,\ \lambda_r<c<\rho_r,\ \mathrm{own}(c)>r\}$ and $\mathrm{cr}=|\mathrm{Cross}|$ (Figure~\ref{fig:porttrack}).

\begin{lemma}[One wire per block]\label{lem:onewire}
A block $B(c,r)$ with $r\ge1$ is visited by two routes iff $(c,r)\in\mathrm{Cross}$, and then by $e_{\mathrm{own}(c)}$ vertically and by $e_r$ horizontally; every other block is visited by at most one route, and $B(c,0)$ only by $e_{\mathrm{own}(c)}$. Moreover $\mathrm{cr}\le m(m-1)$.
\end{lemma}

\begin{proof}
For $r\ge1$ the route of $e_j$ visits $B(c,r)$ iff $c\in\{\lambda_j,\rho_j\}$ and $r\le j$, or $r=j$ and $\lambda_j\le c\le\rho_j$. The first alternative holds only for $j=\mathrm{own}(c)$, the second only for $j=r$. If $\mathrm{own}(c)=r$ this is one route (a corner); otherwise both visit iff $r<\mathrm{own}(c)$ and $\lambda_r<c<\rho_r$. In row $0$ the route of $e_j$ visits only its two port blocks. Each pair $r<l$ gives at most two crossings, at the two port columns of $e_l$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62]
\draw[black!15] (0,0) grid (12,7);
\draw[line width=2.4pt,blue!70!black] (0.5,0.5) -- (2.5,0.5);
\node[below=1pt,font=\scriptsize] at (1.5,0.2) {$v_1$};
\draw[line width=2.4pt,blue!70!black] (3.5,0.5) -- (5.5,0.5);
\node[below=1pt,font=\scriptsize] at (4.5,0.2) {$v_2$};
\draw[line width=2.4pt,blue!70!black] (6.5,0.5) -- (8.5,0.5);
\node[below=1pt,font=\scriptsize] at (7.5,0.2) {$v_3$};
\draw[line width=2.4pt,blue!70!black] (9.5,0.5) -- (11.5,0.5);
\node[below=1pt,font=\scriptsize] at (10.5,0.2) {$v_4$};
\draw[thin] (0.5,0.5) -- (0.5,1.5) -- (3.5,1.5) -- (3.5,0.5);
\node[left=0pt,font=\tiny] at (0,1.5) {$e_1$};
\draw[thin] (1.5,0.5) -- (1.5,2.5) -- (6.5,2.5) -- (6.5,0.5);
\node[left=0pt,font=\tiny] at (0,2.5) {$e_2$};
\draw[thin] (2.5,0.5) -- (2.5,3.5) -- (9.5,3.5) -- (9.5,0.5);
\node[left=0pt,font=\tiny] at (0,3.5) {$e_3$};
\draw[thin] (4.5,0.5) -- (4.5,4.5) -- (7.5,4.5) -- (7.5,0.5);
\node[left=0pt,font=\tiny] at (0,4.5) {$e_4$};
\draw[thin] (5.5,0.5) -- (5.5,5.5) -- (10.5,5.5) -- (10.5,0.5);
\node[left=0pt,font=\tiny] at (0,5.5) {$e_5$};
\draw[thin] (8.5,0.5) -- (8.5,6.5) -- (11.5,6.5) -- (11.5,0.5);
\node[left=0pt,font=\tiny] at (0,6.5) {$e_6$};
\draw[red!70!black,fill=red!15] (1.5,1.5) circle (0.28);
\draw[red!70!black,fill=red!15] (2.5,1.5) circle (0.28);
\draw[red!70!black,fill=red!15] (2.5,2.5) circle (0.28);
\draw[red!70!black,fill=red!15] (4.5,2.5) circle (0.28);
\draw[red!70!black,fill=red!15] (4.5,3.5) circle (0.28);
\draw[red!70!black,fill=red!15] (5.5,2.5) circle (0.28);
\draw[red!70!black,fill=red!15] (5.5,3.5) circle (0.28);
\draw[red!70!black,fill=red!15] (5.5,4.5) circle (0.28);
\draw[red!70!black,fill=red!15] (7.5,3.5) circle (0.28);
\draw[red!70!black,fill=red!15] (8.5,3.5) circle (0.28);
\draw[red!70!black,fill=red!15] (8.5,5.5) circle (0.28);
\end{tikzpicture}
\caption{The port-track drawing of $K_4$ at the level of blocks: $12$ port columns, the vertex branch sets in row $0$ (thick), each edge $e_j$ rising in its left port column to track $j$ and descending in its right port column, and the $11$ crossing blocks (circles), each of which receives a copy of $X$ or $X_3$.}\label{fig:porttrack}
\end{figure}

\begin{proof}[Proof of Proposition~\ref{prop:layout}]
The port-track drawing has transversal crossings exactly in the blocks of $\mathrm{Cross}$. Cutting each route at its crossing blocks gives, for $e_j$ with $k_j$ crossings, the \emph{stations} $v_{\text{left}},(\mathrm{in}_1,\mathrm{out}_1),\dots,(\mathrm{in}_{k_j},\mathrm{out}_{k_j}),v_{\text{right}}$, where $(\mathrm{in}_i,\mathrm{out}_i)$ are the terminals of the $i$-th crossover at entry and exit ($b_0\to a_1$ going up, $a_0\to b_2$ going right, $a_1\to b_0$ going down). We build a grid model of $H'_X$. Let $B(v)$ be the segment of the grid row $y=7$ from the centre of $B(\min I_v,0)$ to that of $B(\max I_v,0)$; these are disjoint since the $I_v$ are. In each crossing block place a copy of the block model of Lemma~\ref{lem:blocks}. Outside crossing blocks, a route runs in each visited block along the middle row or column from the entry midpoint to the centre and on to the exit midpoint (in row $0$ only along $x=7$, $7\le y\le14$, which meets $B(v)$ only at the centre of a port block of $v$). In a crossing block it runs from the entry midpoint backwards along the exit path of the entry terminal into $B(\mathrm{in})$, and leaves $B(\mathrm{out})$ along the exit path of the opposite terminal. Consecutive blocks of a route share a side, and the facing midpoints are adjacent grid points. By Lemma~\ref{lem:onewire} each non-crossing block carries at most one route segment, together, in row $0$, with a piece of some $B(v)$ that the route meets only at its own end, and crossing blocks are handled by Lemma~\ref{lem:blocks}; so the pieces are disjoint, and each arc of $H'_X$ is a grid path between the branch sets of its two stations, with free interior disjoint from the others. For $H'_3$ merge $B(\mathrm{out}_i)$, the interior of the arc and $B(\mathrm{in}_{i+1})$, and likewise $B(\mathrm{out}_{k_j})$ with the last arc and $B(v_{\text{right}})$, which keeps the branch sets connected and disjoint; the first arc realizes the edge of weight $y_{e_j}$. For $K_2$ use the grid points $(0,0)$ and $(1,0)$ of $B(1,0)$, which are unused.
\end{proof}

\section{Constants and gadget tables}\label{app:constants}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
constant (where) & value & use & primes\\
\midrule
leg (L.~\ref{lem:leg}) & $T_1=\frac{16}{21}$, $T_2=\frac45$, $g=\frac{13}4$, $r=-\frac67$ & subst. & $2,3,5,7$\\
centre field (L.~\ref{lem:xor}) & $h^*=-\frac{16939}{22427}=-\frac{13\cdot1303}{41\cdot547}$ & subst. & $41,547$\\
XOR constant (L.~\ref{lem:xor}) & $c_U=\frac{2^{11}3^613^3}{5^37^3\,41\cdot547}$ & inv. & $2,3,5,7,13,41,547$\\
crossover (P.~\ref{prop:crossover}, \ref{prop:planarize}) & $\kappa_X=c_U^3/2^{15}$ & inv. & same\\
exactly-one gadget (L.~\ref{lem:exactlyone}) & weights $-4,2,\frac52,-\frac12$; fields $2,1$ & subst. & $2$\\
exactly-one constant (P.~\ref{prop:pmtoising}) & $\kappa_d=\frac32(-15)^{d-1}$ & inv. & $2,3,5$\\
\midrule
affine gadget (L.~\ref{lem:affine}) & $y=-\frac12,-\frac{11}7,-\frac{128}{41}$ & subst. & $2,7,41$\\
affine constant (P.~\ref{prop:crossover3}) & $c_3=-\frac{2\cdot3^7}{7^3}$ & inv. & $2,3,7$\\
series (ii), $q=3$ (L.~\ref{lem:series}) & $y=-\frac12$; scalar $\frac94$ & subst., inv. & $2,3$\\
series (iii), $q=3$ (L.~\ref{lem:series}) & $y=2,2,-\frac{11}5$; scalar $-\frac{16}5$ & subst., inv. & $2,5$\\
free vertices, extra edge & $q=3$ & inv. & $3$\\
reference, $d\le3$ (P.~\ref{prop:reference}) & $y=-3^{d-2k}$; $q!=6$; $\kappa_w=-8,-64,-5120$ & subst., inv. & $2,3,5$\\
\bottomrule
\end{tabular}
\caption{Constants of the proofs of Theorem~\ref{thm:field}(a) (upper block) and (b) (lower block): substituted (subst.) or inverted (inv.), and the primes at which they fail to be units or become zero. The numerator $1303$ of $h^*$ is harmless: modulo $1303$, $h^*=0$ and $\alpha^3=\beta^3$, and the XOR gadget still works.}\label{tab:primes}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{ccc@{\qquad}ccc@{\qquad}ccc}
\toprule
\# & pair & $y$ & \# & pair & $y$ & \# & pair & $y$\\
\midrule
1 & $(a\,r)$ & $-5$ & 7 & $(b\,r)$ & $\frac72$ & 13 & $(b\,r)$ & $-2$\\
2 & $(a'\,r)$ & $-2$ & 8 & $(b'\,r)$ & $-19$ & 14 & $(b'\,r)$ & $-\frac75$\\
3 & $(a\,r)$ & $-5$ & 9 & $(b\,r)$ & $\frac72$ & 15 & $(b\,r)$ & $-2$\\
4 & $(a\,r)$ & $-\frac13$ & 10 & $(a\,r)$ & $-3$ & 16 & $(a\,r)$ & $\frac13$\\
5 & $(a'\,r)$ & $-\frac35$ & 11 & $(a'\,r)$ & $-\frac53$ & 17 & $(a'\,r)$ & $0$\\
6 & $(a\,r)$ & $-\frac13$ & 12 & $(a\,r)$ & $-3$ & 18 & $(a\,r)$ & $\frac13$\\
\bottomrule
\end{tabular}
\caption{The $18$ switches of the interaction gadget $G$ of Proposition~\ref{prop:gadget}, in order. Each consecutive triple is $Y_{\cdot;r}(y)$ of Lemma~\ref{lem:three}, with middle value $y'=\frac{3y-1}{3-y}$; the values of $t(y)=yy'$ are $10,\frac15,-\frac{133}2,5,\frac{14}5,0$.}\label{tab:gadget}
\end{table}

\paragraph{Leg and gadget values.} The leg of Lemma~\ref{lem:leg} has $W_\Lambda(+,+)=W_\Lambda(-,+)=\frac{468}{245}$ and $W_\Lambda(+,-)=-W_\Lambda(-,-)=\frac{104}{105}$; $c_U=\frac{3280103424}{961557625}$; and $\kappa_X=\frac{1076992496812124640903168}{889049512822547984728515625}$. The exactly-one gadgets $E_1,\dots,E_4$ have $2,5,8,11$ vertices, $1,5,9,13$ edges and constants $\frac32,-\frac{45}2,\frac{675}2,-\frac{10125}2$.

\section{Computer checks}\label{app:checks}

All finite identities were verified by small exact computations, in rational arithmetic unless stated otherwise.

\emph{Field-Ising gadgets.} The spin form agrees with the subgraph form on a test graph; contraction by $t_e=1$, $h_u=0$ was checked on an example; the leg, the XOR gadget and the crossover $X$ were recomputed by brute force over all $2^{17}$ spin configurations of $X$; the subgraph-form constant $\kappa_X$ and the twelve vanishing parity patterns follow by Fourier transform; and the exactly-one gadgets $E_d$ were checked for $d\le4$.

\emph{Grid layout.} The block models of Figure~\ref{fig:blocks} were validated exactly as described in Lemma~\ref{lem:blocks}. For $H$ the triangle, $K_4$, a $4$-cycle with a doubled edge, $K_{3,3}$ and $K_5$, the full port-track grid model was built and validated, substituted into the box as in Lemma~\ref{lem:fieldminors}, and the box polynomial was evaluated by variable elimination modulo the prime $2^{31}-1$ at random points: it equals $\kappa_X^{\mathrm{cr}}I_H$, and $I_H$ once the extra edge is added ($K_5$: $L=300$, $\mathrm{cr}=35$; $K_{3,3}$: $L=270$, $\mathrm{cr}=45$). For $q=3$ (triangle, $K_4$, the multigraph) the substitution of Lemma~\ref{lem:pottsminor} into the box of side $3L-2$ reproduces $P^{(3)}_H$ times the predicted scalar ($K_4$: side $538$, $\mathrm{cr}=11$). These are end-to-end checks of Lemma~\ref{lem:fieldminors}, Propositions~\ref{prop:planarize}, \ref{prop:planarize3}, \ref{prop:layout} and Lemma~\ref{lem:pottsminor} together.

\emph{Potts gadgets.} The series identities of Lemma~\ref{lem:series}; the affine gadget $R$, over all internal colourings for each terminal pattern; the crossover $X_3$; Proposition~\ref{prop:reference} by brute force for $q=2,3,4$ on small graphs (a double edge, a path on four vertices, a $4$-cycle); and the obstruction: the space spanned by the $14$ non-crossing functions $\delta_\pi$ contains $\delta_{13|24}$ for $q=3$ but not for $q=4,5$.

\emph{Characteristics.} All constants were factored; for every prime $3\le p<600$ outside the respective excluded set the crossover $X$ (with $c_U\not\equiv0$), the exactly-one gadgets ($d\le3$), the affine gadget, Lemma~\ref{lem:series}(ii)--(iii) and $\kappa_w\not\equiv0$ ($d\le3$) were verified modulo $p$ by brute force ($102$ primes for the field-Ising constants, $104$ for the $3$-state constants), and $\kappa_w\equiv0$ at $d=\mathrm{ord}_p(9)+1$ was confirmed for $p=7,11,13,101$.

\emph{Switch polynomials.} The trace form against definition \eqref{eq:sw}; Lemma~\ref{lem:three} at ten values of $y$ (both sides times $3-y$ are polynomials of degree at most $3$); the $16\times16$ partial trace of Proposition~\ref{prop:gadget}, entry by entry; Proposition~\ref{thm:pmswitch} at the operator level on $8$ strands for $H=K_2$, and for two gadgets sharing a pair; the bit-level formula $\Sw=\prod_w\kappa'_{d_w}3^{|E|-|V|/2}\PM_H$ for the $4$-cycle, the path on three vertices, the paw, $K_4$, $K_{3,3}$ and a double edge; and, in floating point, the $K_2$ instance written as a $4$-state Potts word on $4$ sites ($511$ letters) and evaluated by transfer matrices.

\emph{Hidden strands.} The Pauli forms of Lemma~\ref{lem:pauli}(b) for $k=2,3$; the character $2^{c(\pi)}$ on all of $S_4$ exactly and on all $720$ elements of $S_6$ in floating point; the Coxeter relations for $k=2,3,4$ and the traces of class representatives of $S_4$, $S_6$, $S_8$ exactly; and $\Sw=(-\frac12)^pP^{(4)}_{\Gamma_U}$ for two planar instances ($6$ vertices and $10$ edges, $8$ vertices and $14$ edges), from definition \eqref{eq:sw} and a brute-force Potts sum.

\emph{Replica moments.} The $\pm J$ identities of Proposition~\ref{prop:moments}, in floating point, on a graph with $4$ sites and $5$ bonds; and the identities $P^{(2)}_G(u)=2^{|V|-|E|}E_G(u+1,u-1)=2^{|V|-|E|}\PM(G^\flat)$ of Lemma~\ref{lem:p2vbp}, exactly at random rational points, for $K_4$, the $2\times3$ grid, a tree and a graph with a double edge.

\emph{Non-planar hosts.} The layout of Lemma~\ref{lem:twolayer} for $24$ graphs ($K_3$, $K_4$, $K_{3,3}$, a $4$-cycle with a doubled edge and $20$ random multigraphs): the $3$-paths stay in the slab, consist of adjacent grid points and have pairwise disjoint interiors avoiding the vertices of $Q$, and the branch sets are disjoint and connected and joined by the upper connectors as claimed.

\end{document}